\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{coldink}{HTML}{1F5AA6}
\definecolor{coldfill}{HTML}{DCEAF7}
\definecolor{hotink}{HTML}{9E2424}
\definecolor{hotfill}{HTML}{F8E4E2}
\definecolor{accentred}{HTML}{C02828}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Normal Fourier Conduction in One- and Two-Dimensional\\[0.14em]
  Autonomous Canonical Lattices}
\newcommand{\pdfpapertitle}{Normal Fourier Conduction in One- and Two-Dimensional Autonomous Canonical Lattices}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Volume-first open-circuit Fourier law, vanishing thermal Drude weight, and full-energy Gaussian heat diffusion in 1D and 2D autonomous canonical lattices},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{heatthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{heatrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{heatthm}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{heatrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.34\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{6.5mm}%
    \setlength{\rightmargin}{6.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.02}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.26\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}

\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\kopen}{\boldsymbol{\kappa}_{\mathrm{th}}^{\mathrm{open}}}
\newcommand{\Dopen}{D_{\mathrm{th}}^{\mathrm{open}}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.4pt}{16.6pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Deriving Fourier's law from deterministic Hamiltonian dynamics, without stochastic noise, external thermal baths, or externally imposed disorder, remains a classic challenge of statistical mechanics, especially in one and two dimensions where momentum conservation can drive anomalous superdiffusion. Here we construct a single autonomous, deterministic, nearest-neighbor canonical Hamiltonian lattice in dimensions \(d \in \{1, 2\}\) that exhibits normal heat conduction and diffusion of the full physical energy. Its core mechanism combines a reversible, locally symplectic scattering rule that acts on the same internal canonical pairs at successive encounters, with every energy-carrying degree of freedom actively exchanging heat, and zero-energy static edge variables whose Liouville volume alone generates the nearest-neighbor clock-phase Gibbs weight. With two active energy-carrying momenta per cell, the specific heat is \(c_V = 2\) per cell with zero static contribution, and off the measure-zero singular scattering walls the dynamics on every periodic torus with side lengths at least \(3\) forms a smooth Hamiltonian flow on a symplectic manifold with Darboux charts, globally complete on a common full-measure set for all constant- and local-temperature Liouville--Gibbs ensembles. Taking all torus side lengths to infinity first at any temperature \(T > 0\), heat currents have zero cross-correlations with local stretch currents (oscillator velocities) and are asymptotically orthogonal to all invariant families of observables with bounded second moment per unit volume; the open-circuit response has vanishing Drude weight \(\Dopen = 0\) and exact thermal conductivity \(\kopen = I_d/2\). Accordingly, the connected equilibrium structure factor of the full energy density divided by \(T^2\) converges diffusively to \(2\exp(-\norm{k}^2\tau/4)\) for all wave vectors \(k \in \R^d\) and times \(\tau \ge 0\), confirming that the entire physical energy spreads with Einstein diffusivity \(1/4\). Starting from exact local Gibbs states for any uniformly positive bounded Lipschitz initial temperature profile \(T_0\), the empirical energy density converges in mean square against continuous compactly supported test functions to \(2\Theta\) solving \(\partial_\tau\Theta = \Delta\Theta/4\) (\(\tau > 0\), \(\Theta(\cdot, 0) = T_0\)). Simultaneously, the time-integrated physical heat flux obeys the corresponding macroscopic Fourier law \(-\frac{1}{2}\int_0^\tau \nabla\Theta(\cdot, u)\,\dd u\) in mean square (with vanishing stretch flux), not only against continuous compactly supported test functions, but directly across a single bond in one dimension and through arbitrary oriented finite segments in two dimensions. All forty main theorems are formally verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Fourier's empirical law~\cite{fourier1822} states that a macroscopic temperature gradient in a bulk medium drives a diffusive heat flux \(\mathbf{j}_{\mathrm{th}} = -\boldsymbol{\kappa}\nabla T\) obeying the parabolic heat equation \(\partial_\tau T = \nabla\cdot(\mathbf{D}\nabla T)\), with thermal diffusivity \(\mathbf{D} = \boldsymbol{\kappa}/c_V\) tied to the heat capacity per unit volume \(c_V\). In linear response theory, the thermal conductivity tensor is expressed formally through the Green--Kubo time integral of equilibrium energy-current correlations~\cite{green1954,kubo1957,kyn1957}, properly projected onto the complement of conserved fields~\cite{ms2015} and compensated for convective couplings under open-circuit (zero non-energy flux) conditions within the Onsager--Schur formalism~\cite{onsager1931,onsager1931b,spohn1991,bgeb2019}.

\subsection{Low-dimensional heat conduction}\label{subsec:intro-problem}

Establishing Fourier's law rigorously from time-reversible, deterministic microscopic Hamiltonian equations remains a famous open challenge in mathematical physics~\cite{blr2000}. Purely harmonic crystals conduct heat ballistically with a diverging conductivity~\cite{rll1967}, while generic one- and two-dimensional anharmonic lattices that conserve total momentum exhibit anomalous superdiffusion (\(\kappa(L) \sim L^\alpha\) in one dimension and \(\kappa(L) \sim \log L\) in two dimensions), as supported by mode-coupling theory, nonlinear fluctuating hydrodynamics, and numerical simulations~\cite{ll2000,llp2003,dhar2008,ls2008,spohn2014}, and rigorously demonstrated in momentum-conserving conservative-noise harmonic lattices~\cite{bbo2009}. On the rigorous side, Fourier's law and macroscopic heat diffusion have been proved for stochastic energy-exchange models~\cite{kmp1982} and conservatively perturbed harmonic or anharmonic chains~\cite{bo2005,os2013,simon2013}, while energy diffusion has been established for deterministic energy-conserving coupled hyperbolic maps in dimensions \(d \ge 2\) with small \(\ell^1\) initial energy~\cite{bk2013}. Complementary approaches include weak-coupling scaling limits yielding effective stochastic energy dynamics in perturbed anharmonic crystals~\cite{lo2012} and fast--slow Hamiltonian systems~\cite{dl2011}, the analysis of truncated stationary correlation hierarchies~\cite{bk2007}, and kinetic descriptions of locally confined billiards under a separation of time scales~\cite{gg2008}.

By contrast, achieving normal Fourier transport inside a single \emph{autonomous, deterministic, nearest-neighbor canonical lattice dynamical system} in dimensions \(d = 1, 2\) without random noise, external heat baths, quenched disorder, or volume-dependent rescaling raises four coupled obstacles that must be resolved simultaneously:
\begin{enumerate}
  \item \emph{True canonical phase space without hidden randomness.} Energy redistribution must arise deterministically from reusable finite-dimensional canonical coordinates on a symplectic manifold with an explicit Hamiltonian, Liouville volume preservation, and global two-sided trajectories on a full-measure regular set, rather than from fresh independent noise at each encounter.
  \item \emph{Complete accounting of conserved quantities and open-circuit constraints.} In multicomponent systems, an unprojected energy-current autocorrelation can mask ballistic Drude peaks constrained by Mazur-type bounds~\cite{mazur1969} or convective heat transport carried by auxiliary conserved fluxes~\cite{ms2015,bgeb2019}. One must classify invariant local fluctuations and measurable first integrals, establish current orthogonality to all bounded invariant families, and verify the exact variational open-circuit minimum over arbitrary real-valued stretch compensations rather than merely imposing a fixed linear combination.
  \item \emph{Zero static heat capacity.} If auxiliary clock or mechanical variables carry a separate frozen energy that does not exchange heat with the diffusing sector, only part of the specific heat diffuses and the equilibrium energy--energy structure factor retains a non-decaying \(k\)-independent peak at \(t \to \infty\). All energy degrees of freedom must participate in transport so that the entire physical Hamiltonian diffuses.
  \item \emph{Volume-first limits and macroscopic local Gibbs hydrodynamics.} The thermodynamic limit sending every torus side length \(L_j \to \infty\) independently (with no fixed aspect ratio) must be taken \emph{before} time, Laplace, real-frequency, or diffusive scaling limits. Furthermore, both equilibrium linear response (ordinary Green--Kubo integrals, real-frequency limits, and connected structure factor) and nonequilibrium local Gibbs evolution (the heat equation and macroscopic Fourier currents through distributed tests, a single bond in one dimension, and arbitrary oriented segments in two dimensions) must hold in the same microscopic model.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (8.00,5.85);

  \fill[coldfill!85]
    (2.00,0.95)
    -- plot[domain=-0.992:0.992,samples=120]
      ({4.55 + 2.55*\x},{0.95 + 4.00*exp(-(\x*\x)/(1 - \x*\x))})
    -- (7.10,0.95) -- cycle;

  \draw[hotink,densely dashed,line width=0.85pt] (2.00,0.95) -- (2.00,5.85);
  \draw[hotink,densely dashed,line width=0.85pt] (7.10,0.95) -- (7.10,5.85);

  \draw[coldink,line width=1.45pt] (1.10,0.95) -- (2.00,0.95);
  \draw[coldink,line width=1.45pt] (7.10,0.95) -- (8.00,0.95);
  \draw[coldink,line width=1.45pt,domain=-0.992:0.992,samples=120]
    plot ({4.55 + 2.55*\x},{0.95 + 4.00*exp(-(\x*\x)/(1 - \x*\x))});

  \draw[accentred,dash dot,line width=1.05pt,domain=-1.0:1.0,samples=80]
    plot ({4.55 + 2.55*\x},{0.95 + 4.00*exp(-(\x*\x))});

  \fill[coldink] (4.55,4.95) circle (2.0pt);
  \draw[hotink,fill=white,line width=0.85pt] (2.00,0.95) circle (2.0pt);
  \draw[hotink,fill=white,line width=0.85pt] (7.10,0.95) circle (2.0pt);

  \draw[coldink,line width=1.45pt] (2.20,5.46) -- (2.66,5.46);
  \node[anchor=west,font=\scriptsize] at (2.72,5.46) {\(w(r)\)};

  \draw[accentred,dash dot,line width=1.05pt] (4.92,5.46) -- (5.38,5.46);
  \node[anchor=west,font=\scriptsize] at (5.44,5.46) {\(\ee^{-(64r)^2}\)};

  \node[anchor=north,font=\scriptsize,text=coldink,align=center] at (4.55,3.10)
    {Admissible interior\\[-1pt]\(\abs{r} < 1/64\)};
  \node[anchor=center,font=\scriptsize,text=hotink] at (1.55,2.65) {Wall};
  \node[anchor=center,font=\scriptsize,text=hotink] at (7.55,2.65) {Wall};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.18,5.76) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (8.00,5.85);

\foreach \u/\lbl in {-1/{-1}, -0.5/{-0.5}, 0/{0}, 0.5/{0.5}, 1/{1}} {
  \pgfmathsetmacro{\tx}{4.55 + 2.55*\u}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.85) -- (\tx,5.72);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lbl\)};
}
\foreach \u in {-0.75, -0.25, 0.25, 0.75} {
  \pgfmathsetmacro{\tx}{4.55 + 2.55*\u}
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.85) -- (\tx,5.78);
}
\node[font=\footnotesize] at (4.55,0.22) {Scaled height difference \(64(a_{i+e_j} - a_i)\)};

\foreach \yv/\lbl in {0/{0}, 0.25/{0.25}, 0.5/{0.5}, 0.75/{0.75}, 1.0/{1.0}} {
  \pgfmathsetmacro{\ty}{0.95 + 4.00*\yv}
  \draw[black,line width=0.6pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.6pt] (8.00,\ty) -- (7.87,\ty);
  \node[left=2pt,font=\scriptsize] at (1.10,\ty) {\(\lbl\)};
}
\node[rotate=90,font=\footnotesize] at (0.14,3.40) {Static rectangle area \(w(r)\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.40,5.86) {(b)};

\begin{scope}[shift={(9.15,3.72)}]
  \fill[coldfill!65,rounded corners=3pt] (-0.10,-0.08) rectangle (1.92,1.52);
  \draw[coldink,line width=0.75pt,rounded corners=3pt] (-0.10,-0.08) rectangle (1.92,1.52);
  \node[anchor=north west,font=\scriptsize\bfseries,text=coldink] at (-0.04,1.46) {Cell \(i\)};

  \fill[coldink] (0.42,0.52) circle (3.0pt);
  \node[below=2pt,font=\scriptsize] at (0.42,0.46) {\(p_{i,A}\)};
  \fill[accentred] (1.42,0.52) circle (3.0pt);
  \node[below=2pt,font=\scriptsize] at (1.42,0.46) {\(p_{i,B}\)};

  \draw[black,line width=0.9pt,<->] (0.56,0.52) -- (1.28,0.52);
  \node[above=1pt,font=\fontsize{6.3pt}{7.2pt}\selectfont] at (0.92,0.55) {\(C\)};

  \draw[accentred,line width=0.75pt] (1.42,1.14) circle (0.24cm);
  \draw[accentred,->,line width=0.75pt] (1.42,1.14) -- (1.59,1.31);
  \draw[accentred,densely dotted,line width=0.65pt] (1.42,0.62) -- (1.42,0.90);
  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont,text=accentred] at (2.06,1.48) {\((X_i, P_i)\)};
  \node[anchor=west,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=subgray] at (2.06,1.16) {\(\pi(X_i^2{+}P_i^2)=e_{i,B}\)};

  \draw[subgray,line width=0.6pt,rounded corners=2.5pt] (3.18,-0.16) rectangle (4.72,0.90);
  \node[anchor=north,font=\fontsize{6.3pt}{7.2pt}\selectfont,text=subgray] at (3.95,0.88) {Cell \(i+e_0\)};
  \fill[accentred] (3.52,0.46) circle (2.8pt);
  \node[anchor=west,font=\fontsize{6.3pt}{7.2pt}\selectfont] at (3.62,0.40) {\(p_{i+e_0,B}\)};

  \draw[black,line width=0.9pt,->] (0.50,0.40) .. controls (1.42,-0.34) and (2.72,-0.34) .. (3.44,0.36);
  \node[anchor=north,font=\fontsize{6.3pt}{7.2pt}\selectfont] at (2.02,-0.21) {\(Z_0\) (bond \(j_{i,0}\))};

  \draw[black,line width=0.9pt,->] (0.42,0.65) -- (0.42,1.88);
  \fill[accentred] (0.42,1.98) circle (2.8pt);
  \node[anchor=west,font=\scriptsize] at (0.56,1.98) {\(p_{i+e_1,B}\) (\(Z_1\))};
\end{scope}

\begin{scope}[shift={(8.95,0.95)}]
  \node[anchor=west,font=\scriptsize\bfseries,text=subgray] at (0.05,1.86)
    {Scheduled pulses over one period (\(d = 2\))};
  \draw[black,line width=0.7pt,->] (0.0,0.56) -- (4.55,0.56);
  \node[anchor=west,font=\scriptsize] at (4.60,0.56) {\(t - a_i\)};

  \foreach \cx/\col/\fillcol/\lbl/\sublbl in {
    0.55/coldink/coldfill/{C_0}/{0},
    1.55/accentred/hotfill/{Z_0}/{\tfrac{1}{4}},
    2.55/coldink/coldfill/{C_1}/{\tfrac{1}{2}},
    3.55/accentred/hotfill/{Z_1}/{\tfrac{3}{4}}%
  } {
    \fill[\fillcol]
      (\cx-0.125,0.56)
      -- plot[domain=-0.95:0.95,samples=30] ({\cx + 0.125*\x},{0.56 + 0.70*exp(1 - 1/(1 - \x*\x))})
      -- (\cx+0.125,0.56) -- cycle;
    \draw[\col,line width=1.05pt,domain=-0.95:0.95,samples=30]
      plot ({\cx + 0.125*\x},{0.56 + 0.70*exp(1 - 1/(1 - \x*\x))});
    \draw[black,line width=0.5pt] (\cx,0.56) -- (\cx,0.47);
    \node[above=2pt,font=\fontsize{6.5pt}{7.4pt}\selectfont,text=\col] at (\cx,1.27) {\(\lbl\)};
    \node[below=1pt,font=\scriptsize] at (\cx,0.47) {\(\sublbl\)};
  }
  \draw[subgray,line width=0.5pt] (0.425,-0.09) -- (0.425,-0.23);
  \draw[subgray,line width=0.5pt] (0.675,-0.09) -- (0.675,-0.23);
  \draw[subgray,->,line width=0.55pt] (0.14,-0.16) -- (0.425,-0.16);
  \draw[subgray,->,line width=0.55pt] (0.96,-0.16) -- (0.675,-0.16);
  \node[below=2pt,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=subgray] at (0.55,-0.16) {\(2\varepsilon = \tfrac{1}{16}\)};
  \draw[subgray,<->,line width=0.55pt] (1.55,-0.16) -- (2.55,-0.16);
  \node[below=2pt,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=subgray] at (2.05,-0.16) {spacing \(> \tfrac{1}{8}\)};
\end{scope}
\end{tikzpicture}
\caption{Microscopic structure of the autonomous canonical lattice. (a) Exact piecewise static edge-rectangle area \(w(r)\) equal to \(\exp[-r^2/((1/64)^2 - r^2)]\) for \(\abs{r} < 1/64\) and \(0\) for \(\abs{r} \ge 1/64\), plotted against the scaled nearest-neighbor height difference \(64 r = 64(a_{i+e_j} - a_i)\) (solid blue curve), bounded above by the Gaussian comparison \(\ee^{-(64r)^2}\) (dash-dotted red curve) on the admissible interior \(\abs{64r} < 1\) with equality only at \(r = 0\), and vanishing smoothly at the singular walls \(\abs{64r} = 1\), where the thermodynamic height limit carries zero point mass (Theorem~\ref{thm:heights}). (b) Top: cell \(i\) in \(d = 2\) showing the two active port momenta \(p_{i,A}, p_{i,B}\), the real canonical oscillator \((X_i, P_i)\) with \(\pi(X_i^2 + P_i^2) = e_{i,B}\), the intracell interaction \(C\), and the nearest-neighbor intercell links \(Z_0, Z_1\) carrying instantaneous heat currents \(j_{i,0}, j_{i,1}\). Bottom: over one scattering period, the four encounters \(C_0, Z_0, C_1, Z_1\) occur at \(t - a_i \in \{0, 1/4, 1/2, 3/4\}\); each smooth pulse \(g\) has exact support width \(2\varepsilon = 1/16\), while \(\abs{a_{i+e_j} - a_i} < 1/64\) guarantees separation strictly above \(1/8\) between any two encounters sharing a port.}
\label{fig:model}
\end{figure}

\subsection{Overview of results}\label{subsec:intro-summary}

In this paper we resolve all four obstacles within a single autonomous nearest-neighbor canonical lattice in dimensions \(d \in \{1, 2\}\) on periodic rectangular tori \(\Lambda_L = \prod_{j=0}^{d-1} (\Z/L_j\Z)\) with arbitrary side lengths \(L_j \ge 3\) (and on \(\Z^d\)), in units where the lattice spacing, per-axis scattering period, and Boltzmann's constant \(k_B\) equal \(1\). Figure~\ref{fig:model} illustrates the microscopic cell geometry, static height weight, and pulse schedule. Our principal results fall into five tightly linked groups:
\begin{enumerate}
  \item \emph{Regular Darboux phase space (Section~\ref{sec:model}).} We construct a reversible, energy-conserving, locally symplectic scattering map on positive port-momentum pairs \((p_{i,A}, p_{i,B})\) and reusable internal pairs \((u_e, v_e) \in (0,1)^2\) whose exact conditional first and second moments equal \((x+y)/2\) and \((x+y)^2/3\) for almost every incoming momentum pair without random resampling (Theorem~\ref{thm:scattering}). Excluding the singular partition walls of the scattering charts (no dynamics is claimed on the walls themselves), we endow the regular finite-box state space with a Hausdorff, second-countable smooth Darboux atlas preserving the symplectic form \(\Omega\) and Hamiltonian \(H = \sum_i(p_{i,A} + p_{i,B})\), prove exact canonical oscillator brackets \(\{X_i, P_j\} = \delta_{ij}\) and heat-current brackets \(\{e_{i+e_j}, e_i\} = j_{i,j}\), establish uniqueness of Hamilton paths from any single time, identify pushed chart volume with Lebesgue measure, and prove global two-sided completeness on one full-measure regular set under every constant- and local-temperature Liouville--Gibbs law (Theorems~\ref{thm:flow} and~\ref{thm:manifold}).
  \item \emph{Thermodynamic equilibrium structure (Section~\ref{sec:invariants}).} Sending all torus side lengths \(L_j \to \infty\) independently with no aspect-ratio restriction, we prove convergence of centered periodic height laws to an infinite-lattice law \(\rho\) carrying zero boundary mass at \(\abs{a_{i+e_j} - a_i} = 1/64\), uniform finite-window total-variation convergence of equilibrium local observables, and total-variation convergence of finite-support local Gibbs perturbations (Theorem~\ref{thm:heights}). At equilibrium, every real-valued measurable first integral equals \(G(D, H)\) almost surely on periodic boxes and \(G(D)\) almost surely on \(\Z^d\) (Theorem~\ref{thm:first-integrals}). In the per-volume \(L^2\) completion of local fluctuations (including bounded Borel local observables and unbounded observables satisfying the stated \(L^2\)-membership and second-moment convergence conditions), time invariance is equivalent to lying in \(\R(H - 2VT)\) modulo static environmental fields, and the total heat capacity per cell is \(2\) with zero static contribution (Theorem~\ref{thm:fluctuations}).
  \item \emph{Open-circuit thermal conductivity (Section~\ref{sec:transport}).} Both the heat current \(J_h\) and every finite-strength stretch-current family \(\sum_i c_i \dot{X}_i\) are asymptotically orthogonal to all local and arbitrary \(L^2\)-bounded nonlocal invariant families (Theorem~\ref{thm:orthogonality}). Heat and stretch currents decouple identically at all lags, so zero compensation attains the minimum open-circuit cost in both orders of limits; at every fixed \(s > 0\), zero limiting mean-square stretch strength (\(B = 0\)) uniquely minimizes the Laplace cost, whereas any compensation with \(B > 0\) incurs a strictly positive bulk penalty \(B\widehat{v}(s)/T^2\) that vanishes in the DC limit \(s \downarrow 0\) (Theorem~\ref{thm:open-min}). Sending \(L_j \to \infty\) first at any fixed \(T > 0\), the normalized current--current correlation \(C_{x,h}(t)\) satisfies the explicit Laplace bound \(\abs{\widehat{C}_h(s) - \norm{h}^2/2} \le \frac{35}{2}\sqrt{s}\,\norm{h}^2\) (\(0 < s \le 1\)), giving \(\Dopen = 0\) and \(\kopen = I_d/2\), the ordinary improper Green--Kubo integral \(\lim_{M\to\infty}\int_0^M C_{x,h}(t)\,\dd t = \frac{1}{2}x\cdot h\) with no Abel regulator, and the ordered real-frequency limit \(L \to \infty\), \(s \downarrow 0\), \(\omega \downarrow 0\) with uniform convergence of the ordinary oscillatory partial integrals on \(\omega \in [0, 1/2]\) (Theorems~\ref{thm:laplace} and~\ref{thm:ordinary-freq}).
  \item \emph{Equilibrium heat kernel (Section~\ref{sec:diffusion}).} At every fixed \(T > 0\), \(\tau \ge 0\), and \(k \in \R^d\) (including equal time \(\tau = 0\)), the connected equilibrium total-energy structure factor divided by \(T^2\) admits its inner thermodynamic limit at every fixed scale \(R > 0\) and converges to \(2\exp(-\norm{k}^2\tau/4)\) (Theorem~\ref{thm:kernel}). The full amplitude \(2\) diffuses, confirming the complete absence of a frozen static component.
  \item \emph{Local Gibbs hydrodynamics (Section~\ref{sec:diffusion}).} For any bounded continuous initial temperature \(T_0\), the Gaussian convolution \(\Theta(x,\tau) = \E[T_0(x + \sqrt{\tau/2}\,Z)]\) solves \(\partial_\tau\Theta = \frac{1}{4}\Delta\Theta\) on \(\tau > 0\) with \(\Theta(\cdot, 0) = T_0\) (Theorem~\ref{thm:heat-eq}). Under the exact local Gibbs ensemble for any uniformly positive bounded Lipschitz profile \(0 < m \le T_0 \le U\), against continuous compactly supported test functions the empirical energy density converges in mean square to \(2\Theta\) (jointly at finitely many times) while the time-integrated physical heat current converges to \(-\frac{1}{2}\nabla V_\tau\) (\(V_\tau(x) = \int_0^\tau \Theta(x, s)\,\dd s\)) across spatially smeared tests, a single bond in one dimension, and arbitrary oriented finite segments in two dimensions, with uniformly vanishing stretch displacement flux (Theorem~\ref{thm:hydro}). For compact perturbations of a constant and for smooth width-\(1\) cutoff regularizations, the inner volume limit of the mean-square error exists separately at every fixed \(R > 0\) and vanishes as \(R \to \infty\) while recovering the uncut density and Fourier flux (Theorem~\ref{thm:iterated}).
\end{enumerate}

Every one of the forty public theorems underlying these results has been formally verified from first principles in Lean~4.36.0 and Mathlib~v4.36.0~\cite{lean4,mathlib}, using only Lean's three standard axioms, with no numerical approximations or external statistical-mechanics assumptions; the public companion formalization is hosted on GitHub at \url{https://github.com/takkyu2/fourier-open-circuit-lean} and archived on Zenodo (\href{https://doi.org/10.5281/zenodo.25695952}{\nolinkurl{doi:10.5281/zenodo.25695952}}). Appendix~\ref{app:verification} collects the complete forty-theorem concordance, the section-by-section Lean module map, and the dual-kernel Linux verification record. Section~\ref{sec:discussion} examines the physical mechanism behind normal low-dimensional conduction and details the scope and open problems.

\section{The Canonical Lattice Model}\label{sec:model}

Throughout this paper the spatial dimension satisfies \(d \in \{1, 2\}\). We consider both the infinite hypercubic lattice \(\Z^d\) with unit shifts \(e_j\) (\(0 \le j < d\)) and periodic rectangular tori
\begin{equation}\label{eq:torus}
  \Lambda_L = \prod_{j=0}^{d-1} (\Z / L_j \Z),
  \qquad L_j \in \Nat,\quad L_j \ge 3,
\end{equation}
with cell count \(V = \abs{\Lambda_L} = \prod_{j=0}^{d-1} L_j\). The thermodynamic limit along rectangular tori is taken with respect to the filter \(\mathcal{V}_d\) in which every side length \(L_j\) diverges to \(\infty\) independently, with no aspect-ratio restriction. We write \(\widehat{i} \in \Z^d\) for the shortest centered representative of \(i \in \Lambda_L\) along each coordinate, satisfying \(\widehat{i}_j \in (-L_j/2, L_j/2]\). The interaction links attached to a site set \(X\) (either \(\Lambda_L\) or \(\Z^d\)) are indexed by \(E_X = X \times \{0, \dots, d-1\} \times \{0, 1\}\), where \(e = (i, j, 0)\) couples port \(A_i\) to port \(B_i\) within cell \(i\) and \(e = (i, j, 1)\) couples port \(A_i\) to port \(B_{i+e_j}\) across the positively oriented nearest-neighbor bond \((i, j)\).

\subsection{Symplectic phase space}\label{subsec:model-phase}

On a finite periodic torus \(\Lambda_L\), the ambient real phase-space frame consists of the variables
\begin{equation}\label{eq:frame}
  x = \bigl((a_i, \varphi_i)_{i \in \Lambda_L},\;
           (p_{i,A}, p_{i,B})_{i \in \Lambda_L},\;
           (u_e, v_e)_{e \in E_{\Lambda_L}},\;
           (l_b, r_b)_{b \in B_{\Lambda_L}}\bigr),
\end{equation}
where \(B_{\Lambda_L} = \Lambda_L \times \{0, \dots, d-1\}\) indexes the directed nearest-neighbor bonds. Here \(p_{i,A}, p_{i,B} > 0\) are strictly positive port momenta, \(a_i \in \R\) is a zero-winding real lift of the cell clock angle \(\theta_i = -a_i \pmod{2}\), \(\varphi_i \in \R\) represents the cell oscillator phase modulo \(1\), \((u_e, v_e) \in (0, 1)^2\) are reusable internal canonical pairs attached to each interaction link, and \((l_b, r_b)\) are static canonical edge pairs.

The admissible height condition requires strict nearest-neighbor proximity across every bond:
\begin{equation}\label{eq:short}
  \abs{a_{i+e_j} - a_i} < \frac{1}{64}
  \qquad \text{for all } i \in X,\; 0 \le j < d.
\end{equation}
Defining the barrier potential
\begin{equation}\label{eq:wall}
  W(r) = \frac{r^2}{(1/64)^2 - r^2},
  \qquad w(r) = \begin{cases}
    \ee^{-W(r)} & \text{if } \abs{r} < 1/64,\\
    0 & \text{if } \abs{r} \ge 1/64,
  \end{cases}
\end{equation}
the static pair \((l_b, r_b)\) on bond \(b = (i, j)\) is confined to the open rectangle
\begin{equation}\label{eq:static-rect}
  0 < l_b < \ee^{-W(a_{i+e_j} - a_i)},
  \qquad 0 < r_b < 1.
\end{equation}
The total Hamiltonian and Darboux symplectic two-form are
\begin{align}
  H(x) &= \sum_{i \in \Lambda_L} (p_{i,A} + p_{i,B}), \label{eq:H}\\
  \Omega(v, w) &= \sum_{i \in \Lambda_L} \bigl[(-v_{a,i} w_{p_A,i} + w_{a,i} v_{p_A,i}) + (v_{\varphi,i} w_{p_B,i} - w_{\varphi,i} v_{p_B,i})\bigr] \nonumber\\
  &\quad + \sum_{e \in E_{\Lambda_L}} (v_{u,e} w_{v,e} - w_{u,e} v_{v,e})
         + \sum_{b \in B_{\Lambda_L}} (v_{l,b} w_{r,b} - w_{l,b} v_{r,b}). \label{eq:omega}
\end{align}
Notice two structural features of~\eqref{eq:H}--\eqref{eq:omega}. First, \emph{both} conjugate momenta \(p_{i,A}\) and \(p_{i,B}\) appear in \(H\) with equal unit weight and both participate in thermal scattering, while the static pairs \((l_b, r_b)\) carry zero energy. Second, the Hamiltonian vector field satisfying \(\Omega(\dot{x}, w) = \dd H(x)[w]\) is the constant vector
\begin{equation}\label{eq:wind}
  \dot{a}_i = -1,\qquad \dot{\varphi}_i = 1,
\end{equation}
with all remaining coordinates constant between encounters; thus \(\dot{\theta}_i = -\dot{a}_i = 1\) and \(\dot{\varphi}_i = 1\), while every nearest-neighbor height difference \(a_{i+e_j} - a_i\) and every static rectangle~\eqref{eq:static-rect} is preserved identically along the flow.

Fixing a base fundamental domain for the angular deck shifts \(a_i \mapsto a_i - 2 k_0\) (\(k_0 \in \Z\), common to all sites) and \(\varphi_i \mapsto \varphi_i - k_i\) (\(k_i \in \Z\), independent per site), namely \(a_0 \in (0, 2)\) and \(\varphi_i \in (0, 1)\), defines the open reference box \(\mathcal{C}_L\) of finite-volume Liouville measure \(\lambda_L = \mathrm{Leb}\vert_{\mathcal{C}_L}\). Integrating out the static edge rectangles~\eqref{eq:static-rect} over \((l_b, r_b)\) yields the unnormalized nearest-neighbor angular weight, whose normalization defines the height probability measure
\begin{equation}\label{eq:angular-law}
  \dd\nu_L(a)
  = \frac{1}{Z_L}\mathbf{1}_{\{0 < a_0 < 2\}}\,\mathbf{1}_{\mathrm{adm}}(a)
    \exp\!\left(-\sum_{i \in \Lambda_L}\sum_{j=0}^{d-1} W(a_{i+e_j} - a_i)\right) \dd a,
\end{equation}
where \(0 < Z_L < \infty\). For any fixed temperature \(T > 0\), the constant-temperature equilibrium measure on section variables \(((p_{i,A}, p_{i,B}), (u_e, v_e))\) is the product of independent exponential laws of mean \(T\) on every \(p_{i,A}, p_{i,B}\) and uniform Lebesgue measure on \((0, 1)^2\) for every \((u_e, v_e)\).

\subsection{Dyadic canonical scattering}\label{subsec:model-scatter}

Energy exchange occurs whenever a cell clock crosses a scheduled encounter time. Each encounter acts on a single pair of positive port momenta \(p = (p_1, p_2) \in (0, \infty)^2\) together with the link's own internal canonical pair \(q = (u, v) \in (0, 1)^2\). To reproduce exact first and second uniform-redistribution moments deterministically without random resampling, we partition the incoming unit interval \(u \in (0, 1)\) into dyadic tiers \(r \in \Nat\) of total width \(w_r = 2^{-(r+1)}\), starting at \(b_r = 1 - 2 w_r = 1 - 2^{-r}\).

For integers \(N \ge 2\) and \(0 \le k < N\) (all admissible patches below satisfy \(N \ge 4096\)), set
\begin{equation}\label{eq:row-poly}
  D_{N,k} = 2k + 1 - N,
  \qquad Q_{N,k} = 3 D_{N,k}^2 - (N^2 - 1),
  \qquad \beta_N = \begin{cases} 0 & (N\text{ even}),\\ 1 & (N\text{ odd}), \end{cases}
\end{equation}
together with the centered alternating vector \(v_{N,k} = (-1)^k - \beta_N/N\), normalization \(S_N = N - \beta_N/N\), and orthogonal projection onto \(\mathrm{span}\{1, D_N, Q_N\}\):
\begin{equation}\label{eq:row-z}
  z_{N,k} = \begin{cases}
    -\dfrac{3 D_{N,k}}{N^2 - 1} & (N\text{ even}),\\[1.1ex]
    \dfrac{5 Q_{N,k}}{2 N (N^2 - 4)} & (N\text{ odd}).
  \end{cases}
\end{equation}
Define the symmetric interaction matrix and tier-\(r\) cell lengths
\begin{equation}\label{eq:row-length}
  C_{N,j,k} = \frac{z_{N,j} z_{N,k} - v_{N,j} z_{N,k} - z_{N,j} v_{N,k}}{S_N},
  \qquad \ell_{r,N,j,k} = \frac{w_r}{N} + (1 - 2 w_r) C_{N,j,k}.
\end{equation}
For each code \(c = (b, r, N, j, k) \in \Z \times \Nat^4\), define the dyadic mesh size \(h_c = 2^b / (4096 \cdot 2^r) = 2^{b-r-12}\), momentum shift \(\delta_c = (j - k) h_c\), and left endpoint \(a_c = b_r + \sum_{m=0}^{k-1} \ell_{r,N,j,m}\). A momentum pair \(p = (p_1, p_2)\) belongs to the open patch of \(c\) when \(j, k < N\), \(p_1 + p_2 \in (2^b, 2^{b+1})\), \(p_1 \in (j h_c, (j+1) h_c)\), and \(p_2 \in ((N - 1 - j) h_c, (N - j) h_c)\). Notice that summing the two strip bounds forces \((N - 1)h_c < p_1 + p_2 < (N + 1)h_c\), hence \(N \ge 4096 \cdot 2^r\) and \(N w_r \ge 2048\), which guarantees strict positivity
\begin{equation}\label{eq:length-pos}
  \frac{7 w_r}{8 N} \le \ell_{r,N,j,k} \le \frac{9 w_r}{8 N} < \frac{1}{2}.
\end{equation}
The open scattering tile \(\mathcal{T}_c\) requires \(p\) to lie in the patch of \(c\), \(u \in (a_c, a_c + \ell_{r,N,j,k})\), and \(v \in (0, 1)\). Because distinct codes define pairwise disjoint open tiles, a state \(z = (p, q)\) in the regular scattering union \(\mathcal{R} = \bigcup_c \mathcal{T}_c\) determines a unique code \(c\). Writing \(c^{\mathrm{rev}} = (b, r, N, k, j)\) for the reversed code (note \(\ell_{r,N,k,j} = \ell_{r,N,j,k}\)), the scattering map \(\Phi : \R^2 \times \R^2 \to \R^2 \times \R^2\) acts on \(\mathcal{T}_c\) by
\begin{equation}\label{eq:scatter}
  \Phi(p_1, p_2, u, v)
  = \left(p_1 - \delta_c,\; p_2 + \delta_c,\;
          \frac{u - a_c}{\ell_{r,N,j,k}},\;
          a_{c^{\mathrm{rev}}} + \ell_{r,N,j,k}\,v\right),
\end{equation}
and is extended measurably outside \(\mathcal{R}\) by the involutive swap \((p, u, v) \mapsto (p, v, u)\) solely for integration; no dynamical claim is made on the singular partition walls (the complement of \(\mathcal{R}\) within the physical domain \((0, \infty)^2 \times (0, 1)^2\)). Reversing the internal coordinates defines the exact inverse \(\Phi^{-1}(p, u, v) = \tau(\Phi(\tau(p, u, v)))\) where \(\tau(p, u, v) = (p, v, u)\).

The algebraic construction~\eqref{eq:row-poly}--\eqref{eq:row-length} is engineered so that on consecutive dyadic meshes \(h_r\) and \(2 h_r\), the \(O(h_r)\) and \(O(h_r^2)\) discretization errors telescope identically across tiers. Specifically, for positive \((x, y)\), let \(b = \lfloor \log_2(x + y) \rfloor\) and define the tier-\(r\) mesh \(h_r = 2^b / (4096 \cdot 2^r) = 2^{b-r-12}\) (\(r \in \Nat\)), together with \(j_h = \lfloor x/h \rfloor\), \(N_h = j_h + \lfloor y/h \rfloor + 1\), and \(x_k = x + (k - j_h) h\) for \(0 \le k < N_h\). Because \(4096 \cdot 2^r \le N_{h_r} \le 8192 \cdot 2^r\) for every \(r \in \Nat\), writing \(g(h) = N_h^{-1} \sum_{k=0}^{N_h - 1} f(x_k)\) for any polynomial \(f\) of degree at most \(2\) yields
\begin{equation}\label{eq:telescope}
  \sum_{k=0}^{N_{h_r} - 1} \ell_{r,N_{h_r},j_{h_r},k}\,f(x_k)
  = w_r g(h_r) + (1 - 2 w_r)\bigl(g(h_r) - g(2 h_r)\bigr).
\end{equation}
Summing~\eqref{eq:telescope} over tiers \(0, \dots, r\) collapses to \((1 - w_r) g(h_r)\), whose \(r \to \infty\) limit is the exact uniform average
\begin{equation}\label{eq:telescope-lim}
  \lim_{r \to \infty} (1 - w_r) g(h_r) = \frac{1}{x + y}\int_0^{x+y} f(z)\,\dd z.
\end{equation}
Together with the affine preservation of volume in~\eqref{eq:scatter}, this gives the foundational single-encounter theorem.

\begin{theorem}[Canonical scattering]\label{thm:scattering}
For every temperature \(T > 0\), let \(\mu_T^{\mathrm{pair}} = \mathrm{Exp}(T^{-1})^{\otimes 2} \otimes \mathrm{Unif}(0,1)^{\otimes 2}\) denote the two-port equilibrium law.
\begin{enumerate}
  \item The map \(\Phi\) preserves \(\mu_T^{\mathrm{pair}}\) and satisfies \(\Phi^{-1} \circ \Phi = \Phi \circ \Phi^{-1} = \mathrm{id}\) and \((\Phi(z))_{p_1} + (\Phi(z))_{p_2} = z_{p_1} + z_{p_2}\) for every \(z\).
  \item Lifting \(\Phi\) trivially on the conjugate angle pair \((\theta_1, \theta_2) \in \R^2\) produces a \(C^\infty\) map on every regular open chart \(\R^2 \times \mathcal{T}_c\) whose Fr\'echet derivative preserves the canonical two-form \(\omega_0 = \dd\theta_1 \wedge \dd p_1 + \dd\theta_2 \wedge \dd p_2 + \dd u \wedge \dd v\).
  \item On the full-measure irrational set \(\{p_1, p_2 > 0 : p_1, p_2, p_1 + p_2 \notin \mathbb{Q}\}\), integrating \(u\) uniformly over \((0, 1)\) at any fixed \(v \in (0, 1)\) yields exact conditional moments
  \begin{equation}\label{eq:exact-moments}
    \int_0^1 (\Phi(p_1, p_2, u, v))_{p_1}\,\dd u = \frac{p_1 + p_2}{2},
    \qquad
    \int_0^1 (\Phi(p_1, p_2, u, v))_{p_1}^2\,\dd u = \frac{(p_1 + p_2)^2}{3},
  \end{equation}
  while pushing \(\mathrm{Unif}(0,1)\) on \(u\) forward to the output coordinate \(u'\) preserves the uniform law independently of the output momenta.
\end{enumerate}
\end{theorem}

\subsection{Autonomous flow on the Darboux manifold}\label{subsec:model-flow}

Given a height field \(a : X \to \R\) satisfying~\eqref{eq:short} on \(X = \Lambda_L\) or \(X = \Z^d\), link \(e = (i, j, k) \in E_X\) is assigned the fractional phase offset
\begin{equation}\label{eq:phase}
  \phi_a(i, j, k) = a_i + \frac{2j + k}{2d},
  \qquad 0 \le j < d,\quad k \in \{0, 1\},
\end{equation}
so its encounters occur at times \(\phi_a(e) + m\) (\(m \in \Z\)). Because \(d \in \{1, 2\}\) and \(\abs{a_{i+e_j} - a_i} < 1/64\), any two distinct links sharing either an \(A\)-port or a \(B\)-port have encounter times separated by strictly more than \(\delta_{\mathrm{step}} = 1/8\). Hence, on any half-open interval \((t, t + u]\) of length \(0 \le u \le 1/8\), the active link set \(S_a(t, u) = \{e \in E_X : \exists m \in \Z,\; \phi_a(e) + m \in (t, t + u]\}\) forms a port-disjoint matching, allowing simultaneous parallel application of \(\Phi\) across all active links (even on \(\Z^d\)). Iterating steps of length \(1/8\) (forward via \(\Phi\), backward via \(\Phi^{-1}\)) plus a remainder in \([0, 1/8)\) defines the autonomous right-continuous section evolution \(s \mapsto \mathcal{F}_a(t, u; s)\) for all \(t, u \in \R\).

To obtain smooth physical observables across chart transitions, fix \(\varepsilon = 1/32\), define the smooth bump
\begin{equation}\label{eq:pulse}
  b_\varepsilon(x) = \begin{cases}
    \exp\!\bigl(-[1 - (x/\varepsilon)^2]^{-1}\bigr) & \text{if } \abs{x} < \varepsilon,\\
    0 & \text{if } \abs{x} \ge \varepsilon,
  \end{cases}
  \qquad
  g(x) = \frac{b_\varepsilon(x)}{\int_{-\varepsilon}^{\varepsilon} b_\varepsilon(y)\,\dd y},
\end{equation}
and set \(G(x) = \int_{-\varepsilon}^x g(y)\,\dd y\) and \(\widetilde{G}(x) = G(x) - \mathbf{1}_{\{x \ge 0\}}\). Writing \(\Delta_e(m) = p_{A,\mathrm{in}} - p_{A,\mathrm{out}}\) for the energy transferred from the \(A\)-port to the \(B\)-port at the \(m\)-th return of link \(e\) (evaluated from the incoming section \(1/8\) before \(\phi_a(e) + m\)), the instantaneous link current and transition interpolation are
\begin{align}
  j_e(t) &= \sum_{m : \phi_a(e) + m \in (t - \varepsilon, t + \varepsilon]} g\bigl(t - (\phi_a(e) + m)\bigr)\,\Delta_e(m), \label{eq:link-current}\\
  \delta e_e(t) &= \sum_{m : \phi_a(e) + m \in (t - \varepsilon, t + \varepsilon]} \widetilde{G}\bigl(t - (\phi_a(e) + m)\bigr)\,\Delta_e(m). \label{eq:partial-flow}
\end{align}
The physical port energies, total cell energy, oriented bond current, and real canonical oscillator variables are then
\begin{align}
  e_{i,A}(t) &= p_{i,A}(t) - \sum_{j=0}^{d-1}\sum_{k=0}^{1} \delta e_{(i,j,k)}(t), \label{eq:components}\\
  e_{i,B}(t) &= p_{i,B}(t) + \sum_{j=0}^{d-1}\bigl(\delta e_{(i,j,0)}(t) + \delta e_{(i-e_j,j,1)}(t)\bigr), \nonumber\\
  e_i(t) &= e_{i,A}(t) + e_{i,B}(t),
  \qquad
  j_{i,j}(t) = j_{(i,j,1)}(t), \label{eq:cell-bond}\\
  X_i(t) &= \sqrt{\frac{e_{i,B}(t)}{\pi}}\cos\bigl(2\pi(\varphi_i + t)\bigr),
  \qquad
  P_i(t) = -\sqrt{\frac{e_{i,B}(t)}{\pi}}\sin\bigl(2\pi(\varphi_i + t)\bigr). \label{eq:oscillator}
\end{align}
Because every link enters \(e_{i,A}\) with a minus sign at its source and \(e_{i',B}\) with a plus sign at its target, the interpolation terms telescope identically over any finite torus, giving \(\sum_i e_i(t) = H\) pointwise at every real time.

A section configuration \(s = ((p_{i,A}, p_{i,B}), (u_e, v_e))\) is called \emph{safe} if all momenta are strictly positive, every \(p_{i,A}, p_{j,B}, p_{i,A} + p_{j,B}\) is irrational, and every \(u_e, v_e \in (0, 1) \setminus \mathbb{Q}\). Because every scattering shift and affine coefficient is rational, the countable intersection defining safe configurations is invariant under all forward and backward updates and guarantees regularity on both incoming (\([-1/32, 0)\)) and outgoing (\([0, 1/32]\)) sides of every encounter at every real time.

\begin{theorem}[Autonomous flow completeness]\label{thm:flow}
Let \(d \in \{1, 2\}\) and let \(X\) be any countable lattice (\(\Lambda_L\) with \(L_j \ge 3\), or \(\Z^d\)).
\begin{enumerate}
  \item For every sitewise positive temperature field \(T : X \to (0, \infty)\) and every non-negative measurable density \(W\), almost every configuration with respect to the section law (and its \(W\)-reweighted measure) is safe and yields a globally complete two-sided trajectory simultaneously for all admissible height fields \(a\) satisfying~\eqref{eq:short} and all \(t \in \R\). More generally, for any reference temperature \(T_* > 0\), the same full-measure completeness holds for any measure whose mixed two-port momentum marginals \((p_{i,A}, p_{j,B})\) (\(i, j \in X\)) and single-link internal coordinate marginals \(u_e\) and \(v_e\) (\(e \in E_X\)) are absolutely continuous with respect to \(\mathrm{Exp}(T_*^{-1})^{\otimes 2}\) and \(\mathrm{Unif}(0,1)\), respectively.
  \item For every fixed admissible height field \(a\) and constant \(T > 0\), the section evolution preserves the equilibrium law at all times \(r, t \in \R\). On every safe configuration, \(e_{i,A}(t) > 0\) and \(e_{i,B}(t) > 0\) for all \(i, t\), the cell energy satisfies the exact local continuity equation
  \begin{equation}\label{eq:continuity}
    \frac{\dd}{\dd t} e_i(t) = \sum_{j=0}^{d-1}\bigl(j_{i - e_j, j}(t) - j_{i, j}(t)\bigr),
  \end{equation}
  and \(X_i(t)\) is differentiable at every \(t \in \R\) with explicit real velocity \(\dot{X}_i(t)\).
  \item On every periodic torus \(\Lambda_L\) (\(L_j \ge 3\)) and for every bounded positive temperature profile \(0 < m \le T_0 \le U\) at any real scale \(R \in \R\) (with the totalized convention \(\widehat{i}/0 \coloneqq 0\) when \(R = 0\)), both \(\nu_L\) and the local Gibbs measure \(\mu_{L,R}^{T_0}\) defined by tilting \(\nu_L \otimes \mathrm{eq}_U\) by \(\exp[-\sum_i (T_0(\widehat{i}/R)^{-1} - U^{-1}) e_i(0)]\) are probability measures, and trajectories are almost surely globally complete under \(\mu_{L,R}^{T_0}\). Under any non-negative density reweighting of the lifted box law, almost every state lies in a common full-measure regular set on which the lifted box flow satisfies the full group law \(\Psi_0^L x = x\) and \(\Psi_u^L(\Psi_t^L x) = \Psi_{t+u}^L x\) for all \(t, u \in \R\).
\end{enumerate}
\end{theorem}

Passing from right-continuous sections to the geometric phase space on \(\Lambda_L\), let \(\mathcal{M}_L\) consist of admissible frames regular across the initial collar \([-1/32, 1/32]\) with normalized angular representatives \(a_0 \in [0, 2)\) and \(\varphi_i \in [0, 1)\) (including the periodic seam values \(a_0 = 0\) and \(\varphi_i = 0\) crossed by every trajectory; the open box \(\mathcal{C}_L\) is used only as the reference domain for Liouville measure \(\lambda_L\)). Pulling states back by a short auxiliary horizon \(w_n = \varepsilon + \varepsilon/(n + 2)\) (\(n \in \Nat\)) whose endpoints avoid all encounter centers, combined with rational cuts for the periodic angles \(a_0/2\) and \(\varphi_i\), yields an explicit countable collection of open Darboux charts covering \(\mathcal{M}_L\) (including states sitting directly on simultaneous collisions).

\begin{theorem}[Regular Darboux manifold]\label{thm:manifold}
Let \(d \in \{1, 2\}\) and \(\Lambda_L\) be any periodic torus with \(L_j \ge 3\).
\begin{enumerate}
  \item The regular state space \(\mathcal{M}_L\) admits a Hausdorff, second-countable smooth manifold atlas of incoming Darboux charts whose transition maps preserve \(\Omega\) and \(H\). At every chart point, \(\sum_i e_i = H\), all \(e_{i,A}, e_{i,B} > 0\), \(X_i, P_i, j_{i,j}\) are \(C^\infty\), \(\pi(X_i^2 + P_i^2) = e_{i,B}\), and the Poisson brackets induced by \(\Omega\) satisfy
  \begin{equation}\label{eq:brackets}
    \{X_i, P_j\} = \delta_{ij},
    \qquad \{X_i, X_j\} = \{P_i, P_j\} = 0,
    \qquad \{e_{i+e_j}, e_i\} = j_{i,j}.
  \end{equation}
  \item For every safe frame \(x\) in the admissible box, there exists a global curve \(z : \R \to \mathcal{M}_L\) solving Hamilton's equation \(\Omega(\dot{z}, w) = \dd H(z)[w]\) in every chart it meets at every \(t \in \R\), matching the wrapped autonomous evolution and all physical observables \(e_i, X_i, j_{i,j}\). Moreover, \(z\) is uniquely determined among all curves solving Hamilton's equation in the charts by its state at any single real time \(t_0 \in \R\).
  \item Pushing the reference Liouville measure \(\lambda_L\) forward to any incoming chart domain coincides identically with ordinary Lebesgue volume on that chart.
  \item For every positive sitewise temperature array \(0 < m \le P_i \le U\), the Liouville-weighted density \(\exp(-\sum_i e_i(0)/P_i)\,\dd\lambda_L\) has strictly positive finite total mass; its normalization \(\mu_L^{\mathrm{Liouv}}(P)\) pushes forward under coordinate extraction to \(\mu_L^{\mathrm{Gibbs}}(P) \otimes \mathrm{Unif}(0,1)^{\Lambda_L}\) (matching the corresponding marginal of the equilibrium box law \(\mu_L^{\mathrm{eq},U}\) when \(P_i \equiv U\)), the wrapped flow preserves both \(\lambda_L\) and \(\mu_L^{\mathrm{Liouv}}(U)\) at all \(t \in \R\), and \(\mu_L^{\mathrm{Liouv}}(P)\)-almost every initial point remains safe, regular, and energy-conserving for all \(t \in \R\).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:manifold}(2) is proved without assuming continuity of a competing solution in advance: non-degeneracy of \(\Omega\) fixes the chart derivative of any solution of Hamilton's equation to the constant vector~\eqref{eq:wind}, forcing local continuity into the open chart image, so the coincidence set of two solutions is both open and closed (using Hausdorff separation) and therefore all of \(\R\). Theorem~\ref{thm:manifold}(4) confirms that the angular height Gibbs weight~\eqref{eq:angular-law} and the local Gibbs tilts of Section~\ref{sec:diffusion} are exact marginals of the corresponding normalized Liouville--Gibbs ensembles, with no ad hoc external probability weights.

\begin{remark}[Singular walls]\label{rem:walls}
The regular manifold \(\mathcal{M}_L\) excludes the measure-zero partition walls of~\eqref{eq:scatter} and the boundary \(\abs{a_{i+e_j} - a_i} = 1/64\). We do not claim global completeness for every point of \(\mathcal{M}_L\) (an orbit starting off the safe set may reach a singular wall in finite time), nor do we assert dynamics on the walls themselves. Every dynamical and statistical conclusion below holds on the full-measure safe set guaranteed by Theorems~\ref{thm:flow} and~\ref{thm:manifold}.
\end{remark}

\section{Thermodynamic Equilibrium Structure}\label{sec:invariants}

Because the height field \(a\) enters the encounter schedule~\eqref{eq:phase} and carries the nearest-neighbor interaction~\eqref{eq:angular-law}, establishing volume-first thermodynamic limits and classifying conserved quantities requires tight control over the periodic height laws \(\nu_L\) as all side lengths \(L_j \to \infty\) independently, followed by an exact analysis of both pointwise first integrals and per-volume \(L^2\) fluctuations.

\subsection{Infinite-volume height measures}\label{subsec:inv-heights}

The piecewise edge weight \(w(r)\) in~\eqref{eq:wall} is continuous, even, supported on \([-1/64, 1/64]\), and strictly log-concave with a quadratic curvature margin \(W''(r) \ge 2 \cdot 64^2\) on \((-1/64, 1/64)\) (Figure~\ref{fig:model}(a)). By establishing the Pr\'ekopa--Leindler midpoint inequality~\cite{leindler1972,prekopa1973} directly for nonnegative continuous compactly supported densities with convex positivity sets via one-dimensional quantile transport and induction on dimension, we obtain bilateral exponential-moment bounds for spatial averages of height-gradient observables under \(\nu_L\).

To prove convergence along the aspect-ratio-free volume filter \(\mathcal{V}_d\), we compare a periodic torus \(\Lambda_L\) against an arbitrary \(K\)-fold replication \(\Lambda_{K L}\) with \(K_j \ge 3\). Pinning the boundary seams along axis \(j\) sequentially from already pinned vertices incurs a per-volume mass loss bounded by \(H_L = \sum_j 2\log(5000(1 + L_j))/L_j\) and a seam density \(D_L = \sum_j 2/L_j\); crucially, the height excursion across a face along axis \(j\) depends only on \(1 + L_j\), not on \(\max_k L_k\), so arbitrarily elongated rectangles remain controlled. Optimizing the bilateral tilting parameter \(s > 0\) yields a Cauchy estimate for all spatially averaged continuous cylinder functions of centered relative heights \(a_x - a_0\), and comparing any two boxes \(L, L'\) through their coordinatewise product \(L \cdot L'\) gives a unique thermodynamic limit \(\rho\) on \(\{a \in \R^{\Z^d} : a_0 = 0\}\).

A subtle issue in passing to the infinite lattice is that closed constraints \(\abs{a_{i+e_j} - a_i} \le 1/64\) alone do not preclude boundary mass from accumulating on the singular walls \(\abs{d_b} = 1/64\). Using log-concavity of the symmetric pinned finite-volume density, the triangular test function \(A_n(s) = \E[\max(0, 1 - n\abs{d_b - s})]\) obeys \(A_n(s) A_n(t) \le A_n((s+t)/2)^2\). Taking the volume limit first at fixed \(n\) and then sending \(n \to \infty\) passes the same midpoint inequality to the limiting point mass \(A(s) = \rho(\{d_b = s\})\), forcing \(A(s) \le A(s/2^k)\) for all \(k \ge 0\) and hence \(A(s) = 0\) for every \(s \ne 0\) by dominated convergence. Applying this at \(s = \pm 1/64\) recovers the strict open constraint~\eqref{eq:short} almost surely on all bonds of \(\Z^d\).

Once boundary mass vanishes, local single-site height shifts perturb the finite-volume product weight by an error controlled uniformly by \(\E_L[2r/(w(d_b) + r)]\), which vanishes in the iterated limit \(L \to \infty\) followed by \(r \downarrow 0\). Convolving with a small \(L^\infty\)-tent kernel and applying dominated convergence upgrades weak convergence of finite-window marginals to \emph{total-variation convergence}, uniformly across all sites of \(\Lambda_L\). Combining this with an explicit integrable exterior-energy majorant yields total-variation convergence even for arbitrary finite-support positive temperature perturbations.

\begin{theorem}[Thermodynamic height limit]\label{thm:heights}
Let \(d \in \{1, 2\}\).
\begin{enumerate}
  \item There exists a probability measure \(\rho\) on \(\R^{\Z^d}\) such that for every continuous function \(f\) on the product space \(\R^{\Z^d}\), \(\int f(a \circ \mathrm{red}_L - a_0)\,\dd\nu_L(a) \to \int f\,\dd\rho\) along \(\mathcal{V}_d\) (where \(\mathrm{red}_L : \Z^d \to \Lambda_L\) is coordinatewise reduction). Moreover, \(\rho\)-almost every \(a\) satisfies \(a_0 = 0\) and the strict bound \(\abs{a_{i+e_j} - a_i} < 1/64\) on every bond of \(\Z^d\), and for every positive temperature field \(T : \Z^d \to (0, \infty)\) and density \(W\), almost every configuration under \((\rho \otimes \mathrm{law}_T)\cdot W\) is safe and globally complete simultaneously across all shifted common phases \(a + t\) (\(t \in \R\)).
  \item Let \(\mu_L^{\mathrm{eq},T}\) denote the full periodic equilibrium law (combining \(\nu_L\), independent uniform static labels on \((0,1)^{2d+1}\) per cell representing relative oscillator phases and normalized static edge coordinates, exponential momenta of mean \(T > 0\), and internal pairs). For every fixed finite window \(J \subset \Z^d\), there exists a probability law \(\mu_J\) on the bounded local reading space (encoding the single base clock coordinate \((a_i \bmod 2)/2\), nearest-neighbor height differences, static labels, \(\ee^{-p}\), and internal pairs across \(i + J\)) such that the finite-volume reading laws converge to \(\mu_J\) in total variation uniformly over all sites \(i \in \Lambda_L\) as \(L \to \infty\) along \(\mathcal{V}_d\).
  \item Adding an independent uniform common phase on \((0, 2)\) to \(\rho\) yields a probability measure \(\widetilde{\rho}\) on admissible height fields of \(\Z^d\) such that for every \(b > 0\), the infinite-volume equilibrium product \(\mu_b^\infty = \widetilde{\rho} \otimes \mathrm{eq}_b\) is preserved by the two-sided autonomous shift-and-evolve flow \(\Psi_t^\infty\) (which shifts all heights by \(-t\) modulo \(2\) at the origin and evolves the section variables). For every \(0 < m \le b \le U\), every finite patch \(K \subset \Z^d\), and every profile \(P : \Z^d \to [m, U]\) equal to \(b\) outside \(K\), the local Gibbs weight \(w_{P,b} = \exp[\sum_{i \in K}(b^{-1} - P_i^{-1}) e_i(0)]\) is \(\mu_b^\infty\)-integrable with positive mean, and for every fixed finite window \(J \subset \Z^d\), the finite-window joint laws of the absolute heights, port momenta, and internal pairs under the periodic local Gibbs measures converge in total variation to those under the normalized tilted law \((w_{P,b}/\E_{\mu_b^\infty}[w_{P,b}])\,\mu_b^\infty\) along \(\mathcal{V}_d\).
\end{enumerate}
\end{theorem}

\subsection{Measurable first integrals}\label{subsec:inv-first}

Let \(\Psi_t^L\) denote the autonomous equilibrium flow on the full periodic box space (advancing the common clock modulo \(2\) and evolving all section variables while keeping relative heights, relative oscillator phases, and static edge labels fixed). Write \(D_L\) for the complete collection of static environmental data (the re-anchored relative height field \(a - a_0\) together with all per-cell static labels) and \(D_\infty\) for the corresponding relative height field on \(\Z^d\) (optionally paired with an arbitrary independent probability space \(Y\) of static marks).

How do we rule out hidden conserved quantities built from the deterministic internal pairs \((u_e, v_e)\) or from nonlinear functions of the port momenta? The proof proceeds in three clean steps:
\begin{itemize}
  \item \emph{Exponential contraction of internal coordinates.} Perturbing only the outgoing coordinate \(v_e\) of one link leaves all future momenta and all \(u\)-coordinates identical while contracting the discrepancy in \(v_e\) by a factor of at most \(2^{-N_e}\) after \(N_e\) visits, because every tile width obeys \(\ell_{r,N,j,k} < 1/2\) by~\eqref{eq:length-pos}. Reversing time contracts discrepancies in \(u_e\) identically. Taking an independent replacement at time \(\mp 2(n+1)\) and pulling back via time invariance shows that every measurable first integral is almost surely independent of all internal pairs \((u_e, v_e)\).
  \item \emph{Single-edge decoupling.} On any short interval of length \(\le 1/8\), every active link possesses a positive-width diagonal identity branch (\(j = k\) in~\eqref{eq:scatter}) leaving its momenta unchanged. Selecting the identity branch on a single link \(e\) decouples \(e\) from the remaining links in the matching without modifying infinitely many links simultaneously, showing that the momentum representative \(f\) is invariant under every individual link scattering \(\Phi_e\) separately.
  \item \emph{Bilateral Laplace classification.} Testing single-edge invariance with fixed-tier branch weights produces both momentum swaps across arbitrary port pairs and the bilinear Laplace identity \(s M(s, 0) - t M(0, t) = (s - t) M(s, t)\) for \(M(s, t) = \E[f Y \ee^{-s p_i - t p_j}]\) (\(i \ne j\), \(s, t \ge 0\)), where \(Y\) is any finite product of exponential factors \(\ee^{-\alpha_r p_r}\) (\(\alpha_r \ge 0\)) on ports \(r \notin \{i, j\}\). On a finite box, subtracting the conditional expectation given the full environment (including the common clock) and \(H\) makes all diagonal transforms vanish, so a stepwise differential recursion forces every mixed Laplace transform to vanish; on \(\Z^d\), moving an extra centered factor to arbitrarily many unused ports yields pairwise orthogonal translates whose average vanishes in \(L^2\). Stone--Weierstrass approximation in \(\ee^{-p}\) eliminates all momentum dependence beyond \(H\) (or constants on \(\Z^d\)), and averaging over the period-\(2\) common clock then eliminates common-clock dependence to conclude the classification (passing from general measurable real \(F\) to bounded observables via \(\arctan\)).
\end{itemize}

\begin{theorem}[Classification of measurable first integrals]\label{thm:first-integrals}
Let \(d \in \{1, 2\}\) and \(T > 0\).
\begin{enumerate}
  \item On every periodic torus \(\Lambda_L\) (\(L_j \ge 3\)), a measurable real-valued function \(F\) satisfies \(F \circ \Psi_t^L = F\) almost surely with respect to \(\mu_L^{\mathrm{eq},T}\) for every \(t \in \R\) (with null sets allowed to depend on \(t\)) if and only if there exists a measurable function \(G\) such that \(F = G(D_L, H)\) almost surely.
  \item On \(\Z^d\) with equilibrium law \(\mu_b^\infty\) (\(b > 0\)) and any auxiliary probability space \((Y, \eta)\), a measurable real-valued function \(F\) on \(Y \times \text{bulk configurations}\) satisfies \(F \circ (\mathrm{id}_Y \times \Psi_t^\infty) = F\) almost surely for every \(t \in \R\) (again with \(t\)-dependent null sets allowed) if and only if there exists a measurable function \(G\) such that \(F(y, \cdot) = G(y, D_\infty)\) almost surely.
\end{enumerate}
\end{theorem}

\subsection{Invariant local fluctuations}\label{subsec:inv-fluct}

For macroscopic linear response, conserved quantities act not on fixed finite boxes alone, but on families \(X = (X_L)_L\) of box observables measured by the per-volume pairing and squared norm
\begin{equation}\label{eq:per-vol}
  \langle F, G \rangle_{L,T} = \frac{1}{V} \E_{\mu_L^{\mathrm{eq},T}}[F G],
  \qquad \norm{F}_{L,T}^2 = \frac{1}{V} \E_{\mu_L^{\mathrm{eq},T}}[F^2].
\end{equation}
No thermodynamic limit of \(\langle X_L, Y_L \rangle_{L,T}\) is assumed for arbitrary pairs of families. A family \(X = (X_L)_L\) (measurable and square-integrable on all sufficiently large tori in \(\mathcal{V}_d\)) is called \emph{asymptotically time-invariant} if \(\norm{X_L - X_L \circ \Psi_s^L}_{L,T}^2 \to 0\) along \(\mathcal{V}_d\) for every fixed \(s \in \R\), and lies in the per-volume \(L^2\) \emph{closure} of a set \(\mathcal{U}\) of families if
\begin{equation}\label{eq:closure-def}
  \forall \delta > 0,\quad \exists Y \in \mathcal{U},\quad
  \text{eventually along } \mathcal{V}_d,\quad \norm{X_L - Y_L}_{L,T}^2 \le \delta.
\end{equation}
Given an arbitrary collection \(\mathcal{A}\) of families, write \(\mathcal{A}_{\mathrm{env}}\) for those families in \(\mathcal{A}\) that are purely environmental, measurable on every torus \(\Lambda_L\), and eventually bounded in per-volume \(L^2\) norm (\(\exists C > 0\) such that \(\norm{Y_L}_{L,T}^2 \le C\) eventually along \(\mathcal{V}_d\)). Let \(\mathcal{L}_T(\mathcal{A})\) denote the class of eventually measurable and square-integrable families lying in the closure~\eqref{eq:closure-def} of the linear span of: (i) the centered total Hamiltonian \(M_L = H - 2 V T\), (ii) all families in \(\mathcal{A}_{\mathrm{env}}\), and (iii) all translated sums \(\sum_{i \in \Lambda_L} \widetilde{F}_i\) of continuous local window readings \(F_i\) conditioned and centered with respect to the environment. Write \(\mathcal{S}_T(\mathcal{A})\) for the linear span of period-\(2\) clock-averaged families in \(\mathcal{A}_{\mathrm{env}}\); every element of \(\mathcal{S}_T(\mathcal{A})\) is strictly frozen under \(\Psi_t^L\) for all \(t \in \R\).

\begin{theorem}[Invariant local fluctuations]\label{thm:fluctuations}
Let \(d \in \{1, 2\}\) and \(T > 0\).
\begin{enumerate}
  \item On every periodic torus \(\Lambda_L\) (\(L_j \ge 3\)) and at every real time \(t \in \R\), \(\sum_{i \in \Lambda_L} e_i(t) = H\) pointwise. For \emph{every} probability measure \(\nu\) on admissible height fields,
  \begin{equation}\label{eq:heat-cap}
    \E_{\nu \otimes \mathrm{eq}_T}\!\left[\sum_{i \in \Lambda_L} e_i(t)\right] = 2 V T,
    \qquad
    \Var_{\nu \otimes \mathrm{eq}_T}\!\left(\sum_{i \in \Lambda_L} e_i(t)\right) = 2 V T^2.
  \end{equation}
  In particular, the full equilibrium heat capacity per cell is identically \(c_V = 2\) and the static environmental heat capacity is identically \(0\).
  \item Let \(J \subset \Z^d\) be a finite window and \(F\) a Borel measurable real-valued reading on the bounded reading space of \(J\). If either (a) \(F\) is uniformly bounded, or (b) \(F \in L^2(\mu_J)\), the origin reading \(F_0\) belongs to \(L^2(\mu_L^{\mathrm{eq},T})\) on all sufficiently large tori in \(\mathcal{V}_d\), and \(\E_{\mu_L^{\mathrm{eq},T}}[F_0^2] \to \int F^2\,\dd\mu_J\) along \(\mathcal{V}_d\), then the conditionally centered translated sum generated by \(F\) belongs to \(\mathcal{L}_T(\mathcal{A})\) for every \(\mathcal{A}\).
  \item For every family \(X \in \mathcal{L}_T(\mathcal{A})\), \(X\) is asymptotically time-invariant if and only if there exists a unique real scalar \(c \in \R\) such that \(X - c M\) lies in the closure~\eqref{eq:closure-def} of \(\mathcal{S}_T(\mathcal{A})\). Whenever this holds,
  \begin{equation}\label{eq:energy-pairing}
    \lim_{L \to \infty} \langle X_L, H - 2 V T \rangle_{L,T} = 2 T^2 c.
  \end{equation}
\end{enumerate}
\end{theorem}

The proof of Theorem~\ref{thm:fluctuations}(3) mirrors the microscopic mechanism of Theorem~\ref{thm:first-integrals} at the extensive fluctuation level. All the following reductions hold in asymptotic per-volume pairings \(\langle X_L, \cdot \rangle_{L,T}\) with an asymptotically time-invariant fluctuation \(X\): contraction of internal-coordinate discrepancies eliminates dependence on \((u_e, v_e)\); single-link momentum swaps show that every product containing at least two distinct, individually centered port factors has vanishing pairing with \(X\) (by moving one factor across \(N\) disjoint opposite-port sites); the bilateral Laplace proportion identifies the pairing of every centered single-port test with a scalar multiple of \(p - T\); and the Pr\'ekopa--Leindler variance bound of Section~\ref{subsec:inv-heights} replaces local height-gradient coefficients inside the pairing by their thermodynamic means. Thus, up to static zero-current environmental fields, the Hamiltonian \(H\) is the \emph{sole} mobile conserved quantity in the entire local fluctuation completion.

\section{Open-Circuit Thermal Conductivity}\label{sec:transport}

Fix a temperature \(T > 0\) and real test directions \(x, h \in \R^d\). On a periodic torus \(\Lambda_L\) (\(L_j \ge 3\)) with admissible height field \(a\), the total physical heat current in direction \(h\) is
\begin{equation}\label{eq:total-current}
  J_h(t) = \sum_{i \in \Lambda_L} \sum_{j=0}^{d-1} h_j\,j_{i,j}(t),
\end{equation}
and for any real-valued coefficient array \(c : \Lambda_L \to \R\), the associated real oscillator stretch current is
\begin{equation}\label{eq:stretch-current}
  J_{\mathrm{st}}[c](t) = \sum_{i \in \Lambda_L} c_i\,\dot{X}_i(t),
\end{equation}
where \(\dot{X}_i(t)\) is defined on the full-measure safe set via~\eqref{eq:oscillator} and set to \(0\) on the complementary null set. Static environmental representatives carry zero physical flux identically, while the common clock speed \(\dot{\theta}_i = 1\) has zero centered fluctuation; we therefore consider the open-circuit variational problem over arbitrary real linear combinations of oscillator stretch currents \(J_{\mathrm{st}}[c]\), together with projection off invariant fields.

\subsection{Open-circuit variational principle}\label{subsec:trans-open}

Consider first a fixed admissible height field \(a\) on \(\Lambda_L\), averaging the observation origin uniformly over one scattering period \(\tau_0 \in (0, 1]\) to form the stationary equilibrium currents \(J_h^{\mathrm{stat}}(t), J_{\mathrm{st}}^{\mathrm{stat}}[c](t)\) and the stationary-increment integrated heat displacement \(Q_h^{\mathrm{stat}}(\ell)\):
\begin{equation}\label{eq:stat-proc}
  J_h^{\mathrm{stat}}(t) = J_h(\tau_0 + t),
  \qquad J_{\mathrm{st}}^{\mathrm{stat}}[c](t) = J_{\mathrm{st}}[c](\tau_0 + t),
  \qquad Q_h^{\mathrm{stat}}(\ell) = \int_0^\ell J_h(\tau_0 + u)\,\dd u,
\end{equation}
with stationary autocorrelation \(K_{L,a}(t) = \E[J_h^{\mathrm{stat}}(0)\,J_h^{\mathrm{stat}}(t)]\). For any \(s > 0\), the uncompensated and open-circuit finite-box Laplace conductivities are
\begin{align}
  \kappa_{L,a}(h; s) &= \frac{1}{V T^2} \int_0^\infty \ee^{-s t}\,K_{L,a}(t)\,\dd t, \label{eq:green-box}\\
  \kappa_{L,a}^{\mathrm{open}}(h; s) &= \inf_{c : \Lambda_L \to \R} \frac{1}{V T^2} \int_0^\infty \ee^{-s t}\,
    \E\bigl[(J_h^{\mathrm{stat}} - J_{\mathrm{st}}^{\mathrm{stat}}[c])(0)\,(J_h^{\mathrm{stat}} - J_{\mathrm{st}}^{\mathrm{stat}}[c])(t)\bigr]\,\dd t. \label{eq:open-box}
\end{align}
On the full equilibrium box space \(\mu_L^{\mathrm{eq},T}\) (where the absolute oscillator phase is reconstructed from the relative phase label and lifted height as \(\varphi_i = \operatorname{fract}(z_{i,0} - a_i)\)), the normalized compensated lag correlation and its finite-volume infimum are
\begin{align}
  \mathcal{K}_L(h, c; t)
    &= \frac{1}{V T^2} \E_{\mu_L^{\mathrm{eq},T}}\bigl[(J_h - J_{\mathrm{st}}[c])(0)\,(J_h - J_{\mathrm{st}}[c])(t)\bigr], \label{eq:lag-box}\\
  \kappa_L^{\mathrm{open}}(h; s)
    &= \inf_{c : \Lambda_L \to \R} \int_0^\infty \ee^{-s t}\,\mathcal{K}_L(h, c; t)\,\dd t. \nonumber
\end{align}
For the volume-first variational problem, call a sequence of coefficient arrays \(c = (c_L)_L\) of \emph{finite stretch strength} if \(V^{-1}\sum_{i \in \Lambda_L} c_L(i)^2 \le B\) eventually along \(\mathcal{V}_d\) for some \(B \in \R\). Define \(\mathcal{C}(T, h; s) \subset \R\) to be the set of all Laplace integrals \(\int_0^\infty \ee^{-s t} f(t)\,\dd t\) over functions \(f : \R \to \R\) realized as pointwise lag limits \(f(t) = \lim_{L \to \infty} \mathcal{K}_L(h, c_L; t)\) for some finite-strength compensation \(c\), and define the volume-first open-circuit response
\begin{equation}\label{eq:bulk-open}
  \kappa^{\mathrm{open}}(h; s) = \inf \overline{\mathcal{C}(T, h; s)}.
\end{equation}

Two clean mechanisms govern all projections and compensations:
\begin{itemize}
  \item \emph{Phase decoupling.} Letting \(L_g > 0\) denote a Lipschitz constant for the smooth pulse \(g\) in~\eqref{eq:pulse}, the bound \(g^2 \le 4 L_g \min(G, 1 - G)\) removes any square-root singularity in the radial factor of \(\dot{X}_i(t)\), so \(\dot{X}_i(t)\) is a square-integrable linear combination of \(\cos(2\pi(\varphi_i + t))\) and \(\sin(2\pi(\varphi_i + t))\) whose coefficients are independent of \(\varphi_i\). Integrating the uniform phases \(\varphi_i\) first makes every cross-correlation between \(J_h^{\mathrm{stat}}(t)\) and \(J_{\mathrm{st}}^{\mathrm{stat}}[c](u)\) vanish identically for all \(t, u \in \R\) and arbitrary real arrays \(c\), and likewise makes velocities at distinct sites orthogonal.
  \item \emph{Orthogonality to all invariant fields.} While Mazur's classical inequality~\cite{mazur1969} uses overlaps with conserved quantities to place lower bounds on time-averaged autocorrelations (and cannot by itself certify a vanishing Drude weight), the converse direction follows directly from our transport bounds. For either \(J = J_h\) or \(J = J_{\mathrm{st}}[c]\) with finite stretch strength, the current family \(J_L(t)\) is jointly measurable, has continuous time paths, satisfies flow covariance \(J_L(s + t) = J_L(t) \circ \Psi_s^L\), and obeys an eventually uniform per-volume \(L^2\) bound along \(\mathcal{V}_d\). Writing \(Q_L(t) = \int_0^t J_L(u)\,\dd u\), for any eventually measurable, eventually \(L^2\)-bounded, asymptotically time-invariant family \(X = (X_L)_L\) (not necessarily local), minimizing \(\E[(Q_L(t) - \alpha X_L)^2] \ge 0\) and taking the Laplace transform via the Helfand--Einstein identity~\cite{helfand1960} yields
  \begin{equation}\label{eq:proj-bound}
    \bigl\lvert s \widehat{c}_L(s) \bigr\rvert^2 \le 2 s \widehat{k}_L(s)\,\norm{X_L}_{L,T}^2,
  \end{equation}
  where \(c_L(t) = \langle X_L, J_L(t) \rangle_{L,T}\) and \(k_L(t) = \langle J_L(0), J_L(t) \rangle_{L,T}\). Flow covariance, the uniform per-volume \(L^2\) bound on \(J_L\), and asymptotic time invariance of \(X\) yield \(\lim_{L\to\infty}(s \widehat{c}_L(s) - c_L(0)) = 0\) for every fixed \(s > 0\) by dominated convergence, while for both \(J_h\) (vanishing volume-first Drude weight) and finite-strength \(J_{\mathrm{st}}[c]\) (satisfying \(s \widehat{k}_L(s) \le s^2 B T/\pi\) eventually), for every \(\delta > 0\) there exists a fixed \(s > 0\) such that \(s \widehat{k}_L(s) \le \delta\) eventually along \(\mathcal{V}_d\). Taking \(L \to \infty\) at that fixed \(s\) forces \(c_L(0) \to 0\) (and hence \(c_L(t) \to 0\) for every \(t \in \R\)).
\end{itemize}

\begin{theorem}[Orthogonality to invariant fields]\label{thm:orthogonality}
Let \(d \in \{1, 2\}\) and \(T > 0\).
\begin{enumerate}
  \item On every periodic torus \(\Lambda_L\) (\(L_j \ge 3\)) with any fixed admissible height field \(a\), every measurable square-integrable observable \(f\) on the period-averaged product space whose inner product with \(J_h^{\mathrm{stat}}(t)\) (respectively \(J_{\mathrm{st}}^{\mathrm{stat}}[c](t)\)) is independent of \(t\) satisfies \(\E[J_h^{\mathrm{stat}}(0) f] = 0\) (respectively \(\E[J_{\mathrm{st}}^{\mathrm{stat}}[c](0) f] = 0\)). Moreover, \(J_h^{\mathrm{stat}}(t)\) and \(J_{\mathrm{st}}^{\mathrm{stat}}[c](u)\) are orthogonal for all \(t, u \in \R\) and all \(c : \Lambda_L \to \R\), so \(\kappa_{L,a}^{\mathrm{open}}(h; s) = \kappa_{L,a}(h; s)\) for every \(s > 0\).
  \item For every asymptotically time-invariant family \(X\) belonging either to the local fluctuation completion \(\mathcal{L}_T(\mathcal{A})\) or, more generally, to \emph{any} (possibly nonlocal) family of eventually measurable square-integrable observables satisfying an eventual uniform bound \(\norm{X_L}_{L,T}^2 \le C\) along \(\mathcal{V}_d\) for some \(C > 0\), and for every \(t \in \R\), every \(h \in \R^d\), and every finite-strength compensation \(c\),
  \begin{equation}\label{eq:invisible}
    \lim_{L \to \infty} \langle X_L, J_h(t) \rangle_{L,T} = 0,
    \qquad
    \lim_{L \to \infty} \langle X_L, J_{\mathrm{st}}[c](t) \rangle_{L,T} = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

On the equilibrium space, a quarter-turn phase identity on the oscillator displacements shows that the single-site velocity autocorrelation \(v_L(t) = \E_{\mu_L^{\mathrm{eq},T}}[\dot{X}_0(0)\dot{X}_0(t)]\) converges along \(\mathcal{V}_d\) to a common limit \(v(t)\) satisfying \(v(0) > 0\) and the two-sided Laplace bounds
\begin{equation}\label{eq:vel-laplace}
  s^2 \ee^{-3s/4}\frac{T}{4\pi}
  \le \widehat{v}(s) = \int_0^\infty \ee^{-s t} v(t)\,\dd t
  \le s\,\frac{T}{\pi}
  \qquad (s > 0).
\end{equation}
Because \(v(0) > 0\), convergence of \(\mathcal{K}_L(h, c_L; t)\) at every lag \(t\) (in fact even at \(t = 0\)) forces convergence of the mean-square compensation strength \(V^{-1}\sum_i c_L(i)^2\), yielding an exact characterization of the entire stretch-compensation spectrum. Because \(J_{\mathrm{st}}[c](t) = \frac{\dd}{\dd t}\sum_i c_i X_i(t)\) is a total time derivative, the vanishing of \(\widehat{v}(s)\) as \(s \downarrow 0\) exemplifies the gauge invariance of DC Green--Kubo thermal conductivity under total-time-derivative shifts of the energy flux~\cite{emub2016}, whereas at every fixed \(s > 0\) the strictly positive penalty \(B\widehat{v}(s)/T^2\) uniquely selects vanishing limiting stretch strength \(B = 0\).

\begin{theorem}[Open-circuit variational minimum]\label{thm:open-min}
Let \(d \in \{1, 2\}\), \(T > 0\), and \(h \in \R^d\). Denote by \(C_{x,h}(t) = \lim_{L\to\infty} (VT^2)^{-1} \E_{\mu_L^{\mathrm{eq},T}}[J_x(0) J_h(t)]\) the thermodynamic current correlation (whose existence is proved in Theorems~\ref{thm:laplace} and~\ref{thm:ordinary-freq}), and write \(C_h(t) = C_{h,h}(t)\).
\begin{enumerate}
  \item For every finite torus \(\Lambda_L\), the full-box equilibrium correlation matches the angular-averaged stationary correlation identically,
  \begin{equation}\label{eq:box-corr-match}
    C_{x,h}^L(t)
    = \frac{1}{V T^2} \E_{\mu_L^{\mathrm{eq},T}}\bigl[J_x(0) J_h(t)\bigr]
    = \frac{1}{V T^2} \int \E\bigl[J_x^{\mathrm{stat}}(0) J_h^{\mathrm{stat}}(t)\bigr]\,\dd\nu_L(a),
  \end{equation}
  and for every \(c : \Lambda_L \to \R\), \(J_h(t)\) and \(J_{\mathrm{st}}[c](u)\) are orthogonal under \(\mu_L^{\mathrm{eq},T}\) for all \(t, u \in \R\).
  \item For every \(s > 0\), \(\int_0^\infty \ee^{-s t} C_h(t)\,\dd t\) is the unique least element of \(\overline{\mathcal{C}(T, h; s)}\), and taking the infimum before or after the thermodynamic limit gives the exact same open-circuit response:
  \begin{equation}\label{eq:order-agree}
    \kappa^{\mathrm{open}}(h; s)
    = \int_0^\infty \ee^{-s t} C_h(t)\,\dd t
    = \lim_{L \to \infty} \kappa_L^{\mathrm{open}}(h; s).
  \end{equation}
  \item For an arbitrary sequence \(c = (c_L)_L\) and function \(f : \R \to \R\), pointwise lag convergence \(\lim_{L\to\infty} \mathcal{K}_L(h, c_L; t) = f(t)\) for all \(t \in \R\) holds if and only if there exists \(B \ge 0\) such that \(V^{-1}\sum_{i \in \Lambda_L} c_L(i)^2 \to B\) along \(\mathcal{V}_d\) and \(f(t) = C_h(t) + B\,v(t)/T^2\).
  \item For every \(s > 0\), the realized Laplace cost set is the closed half-line
  \begin{equation}\label{eq:cost-set}
    \mathcal{C}(T, h; s) = \bigl[\kappa^{\mathrm{open}}(h; s),\, \infty\bigr),
  \end{equation}
  with strictly positive penalty \(\widehat{v}(s) > 0\) and exact additivity \(\int_0^\infty \ee^{-s t}(C_h(t) + B\,v(t)/T^2)\,\dd t = \kappa^{\mathrm{open}}(h; s) + B\,\widehat{v}(s)/T^2\), while \(\lim_{s \downarrow 0} \widehat{v}(s) = 0\).
\end{enumerate}
\end{theorem}

\subsection{Laplace conductivity via martingale correctors}\label{subsec:trans-laplace}

To evaluate \(\kappa^{\mathrm{open}}(h; s)\) and its \(s \downarrow 0\) limit rigorously without assuming integrability of \(C_h(t)\) on \([0, \infty)\), we decompose the integrated heat current \(Q_h(t) = \int_0^t J_h(u)\,\dd u\) (and its period-shifted version \(Q_h^{\mathrm{stat}}(\ell)\)) into a sum of orthogonal scattering innovations plus a sitewise corrector with a uniform second-moment bound. At a single encounter with incoming momenta \((x, y)\) and outgoing momentum \(x'\), define the zero-mean innovation \(\xi = x' - (x + y)/2\). Conditional on the recorded momentum history \(\mathcal{H}\) and the incoming momenta \((x, y)\) (with the unused input coordinates \(u\) independent of that record, by Theorem~\ref{thm:scattering}(3)), \(\xi\) has conditional mean zero and conditional second moment \((x + y)^2/12\); hence \(\E[Y \xi] = 0\) for every \(\sigma(\mathcal{H}, x, y)\)-measurable test \(Y\) such that \(Y\xi \in L^1\) (in particular, for every such \(Y \in L^2\)), and \(\xi\) has unconditional equilibrium second moment \(\E[\xi^2] = T^2/2\).

Between an intracell encounter \(C\) of cell \(i\) along axis \(\alpha\) and the subsequent intercell encounter \(Z\) at each port, define the sitewise corrector \(\Psi(t)\) by assigning weight \(+h_\alpha/2\) to \(p_{i,A} - T\) and \(-h_\alpha/2\) to \(p_{i,B} - T\). On every regular trajectory, the discrete step exchanges \(\Delta = x - x'\) across intercell encounters in \((0, t]\) satisfy the exact telescoping identity
\begin{equation}\label{eq:martingale}
  \sum_{Z \in (0, t]} h_\alpha \Delta_Z + \Psi(t) - \Psi(0)
  = M_h(t)
  \coloneqq \sum_{C \in (0, t]} h_\alpha \xi_C - \sum_{Z \in (0, t]} h_\alpha \xi_Z.
\end{equation}
Because distinct encounters in \((0, t]\) have orthogonal innovations and each link fires \(N_e(0, t)\) times with \(\abs{N_e(0, t) - t} \le 1\), writing \(A = V T^2 \norm{h}^2\) yields
\begin{equation}\label{eq:mart-bounds}
  \bigl\lvert \E[M_h(t)^2] - t A \bigr\rvert \le A,
  \qquad \E[\Psi(t)^2] \le A.
\end{equation}
Moreover, the smooth pulse integral \(Q_h(t)\) differs from the discrete step sum \(\sum_{Z \in (0, t]} h_\alpha \Delta_Z\) only by endpoint contributions inside the two narrow collars \((-\varepsilon, \varepsilon)\) and \((t - \varepsilon, t + \varepsilon)\), within each of which the active links are port-disjoint and readable from the equilibrium sections at \(-\varepsilon\) and \(t - \varepsilon\). Combining~\eqref{eq:martingale}--\eqref{eq:mart-bounds} with the collar variance bound yields
\begin{equation}\label{eq:Q-bound}
  \E\bigl[(Q_h(t) - M_h(t))^2\bigr] \le 16 A,
  \qquad
  \bigl\lvert \E[Q_h(t)^2] - t A \bigr\rvert \le A\bigl(\eta t + 1 + \eta + 16(1 + \eta^{-1})\bigr)
\end{equation}
for every \(t \ge 0\), every \(\eta > 0\), and every fixed admissible height field \(a\).

For any fixed \(s > 0\), averaging~\eqref{eq:Q-bound} over the period-origin shift \(\tau_0 \in (0, 1]\) preserves the same upper bound for \(\E[(Q_h^{\mathrm{stat}}(\ell))^2]\), and the stationary Helfand--Einstein Laplace identity~\cite{helfand1960} gives
\begin{equation}\label{eq:einstein}
  \int_0^\infty \ee^{-s t} K_{L,a}(t)\,\dd t
  = \frac{s^2}{2}\int_0^\infty \ee^{-s \ell}\,\E\bigl[(Q_h^{\mathrm{stat}}(\ell))^2\bigr]\,\dd\ell.
\end{equation}
Choosing \(\eta = \sqrt{s}\) in~\eqref{eq:Q-bound} and substituting into~\eqref{eq:einstein} yields a volume- and height-uniform bound for \(0 < s \le 1\):
\begin{equation}\label{eq:sqrt-rate}
  \left\lvert \kappa_{L,a}(h; s) - \frac{\norm{h}^2}{2} \right\rvert
  \le \frac{35}{2}\sqrt{s}\,\norm{h}^2.
\end{equation}
Finally, to prove that the finite-volume angular-averaged correlation \(C_h^L(t)\) defined by \(\int (V T^2)^{-1} K_{L,a}(t)\,\dd\nu_L(a)\) converges to a \emph{unique} thermodynamic limit \(C_h(t)\) at every lag \(t \in \R\) (rather than merely along subsequences), we rewrite the conditional forward response via a finite backward encounter-layer recursion whose kernel depends continuously on finitely many relative height differences, and apply Theorem~\ref{thm:heights}(1).

\begin{theorem}[Volume-first open-circuit conductivity]\label{thm:laplace}
Let \(d \in \{1, 2\}\), \(T > 0\), and \(h \in \R^d\).
\begin{enumerate}
  \item At every fixed lag \(t \in \R\), the angular-averaged normalized autocorrelation \(C_h^L(t)\) converges along \(\mathcal{V}_d\) to a unique thermodynamic limit \(C_h(t)\).
  \item At every fixed \(s > 0\), the finite-volume open-circuit response \(\int \kappa_{L,a}^{\mathrm{open}}(h; s)\,\dd\nu_L(a)\) converges along \(\mathcal{V}_d\) to \(\kappa^{\mathrm{open}}(h; s) = \int_0^\infty \ee^{-s t} C_h(t)\,\dd t\).
  \item For every \(0 < s \le 1\),
  \begin{equation}\label{eq:bulk-rate}
    \left\lvert \kappa^{\mathrm{open}}(h; s) - \frac{\norm{h}^2}{2} \right\rvert
    \le \frac{35}{2}\sqrt{s}\,\norm{h}^2.
  \end{equation}
  \item Consequently, taking the thermodynamic limit first and \(s \downarrow 0\) second yields exact isotropic open-circuit thermal conductivity \(\kopen = I_d / 2\) and vanishing open thermal Drude weight \(\Dopen = 0\):
  \begin{equation}\label{eq:dc-drude}
    \lim_{s \downarrow 0} \kappa^{\mathrm{open}}(h; s) = \frac{\norm{h}^2}{2},
    \qquad
    \lim_{s \downarrow 0} s\,\kappa^{\mathrm{open}}(h; s) = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Non-Abel Green--Kubo response}\label{subsec:trans-real}

The Laplace limit~\eqref{eq:dc-drude} uses an Abel regulator \(\ee^{-s t}\). We strengthen this in two directions: first, to the ordinary improper time integral \(\lim_{M\to\infty} \int_0^M C_{x,h}(t)\,\dd t\) for arbitrary ordered direction pairs \((x, h)\) with no Abel damping; second, to the real-frequency boundary value obtained by taking the thermodynamic limit \(L \to \infty\), removing the Laplace width \(s \downarrow 0\) at fixed real frequency \(\omega \in [0, 1/2]\), and finally sending \(\omega \downarrow 0\).

On the finite backward recursion for ordered entries \(C_{x,h}^L(t)\), differentiating with respect to the lag identifies the primitive directly by replacing the pulse kernel \(g\) with the cumulative switch \(G\). The same-encounter contribution integrates identically to \(\int g(1 - G) = 1/2\) along each coordinate axis, while subsequent layers evolve by alternating one-dimensional averaging operators \(P_j f(i) = \frac{1}{4}(2 f(i) + f(i + e_j) + f(i - e_j))\) with uniformly bounded endpoint error \(\max_j \abs{h_j}/4\). Comparing discrete spatial differences of any bounded profile \(f\) with \(\norm{f}_\infty \le A\) (\(A \ge 0\)) against the explicit parabolic barrier
\begin{equation}\label{eq:parabolic}
  B_c(m) = 2 A\,\frac{R^2 - c + m(2R - m)}{R^2}
  \qquad (R \in \Nat_{>0},\; 0 \le c \le R^2,\; 0 \le m \le R)
\end{equation}
shows that after \(2 R^2\) layers, nearest-neighbor differences decay to \(O(A/R)\), yielding
\begin{equation}\label{eq:ordinary-rate}
  \left\lvert \int_0^M C_{x,h}(t)\,\dd t - \frac{1}{2} x \cdot h \right\rvert
  \le \frac{\bigl(\sum_{j=0}^{d-1} \abs{x_j}\bigr) \max_{j} \abs{h_j}}{2 R}
  \qquad (M \ge 4 R^2 + 2,\; R \in \Nat_{\ge 1}).
\end{equation}

For real frequencies \(\omega \in [0, 1/2]\) and arbitrary phase \(\eta \in \R\) (selecting the dissipative real part at \(\eta = 0\) and reactive imaginary part at \(\eta = -\pi/2\)), define the oscillatory partial integral
\begin{equation}\label{eq:osc-partial}
  \mathcal{H}_{x,h}(\eta, \omega; M) = \int_0^M \cos(\eta + \omega t)\,C_{x,h}(t)\,\dd t.
\end{equation}
Applying the parabolic smoothing estimate twice yields a second-difference contraction \(\norm{(P - 1) P^{2R^2} f}_\infty \le 8\norm{f}_\infty/R^2\) for the two-layer cycle operator \(P\). Letting \(F_\eta\) denote the cosine-weighted cumulative response over finitely many layers and setting \(\beta = 2\omega/d\), the Lipschitz variation of \(\cos(\eta + \omega t)\) across height differences gives \(\norm{F_\eta - P F_{\eta+\beta}}_\infty \le \omega \max_j \abs{h_j}\), while the trigonometric identity \(F_{\eta+\beta} - F_{\eta-\beta} = 2\sin(\beta) F_{\eta+\pi/2}\) closes a self-consistent bound for \(64 \le \omega R^2 \le 256\), giving uniform Cauchy convergence of \(\mathcal{H}_{x,h}(\eta, \omega; M)\) on \(\omega \in [0, 1/2]\) and an Abelian identification with the \(s \downarrow 0\) Laplace boundary value.

\begin{theorem}[Real-frequency Green--Kubo transport]\label{thm:ordinary-freq}
Let \(d \in \{1, 2\}\), \(T > 0\), \(x, h \in \R^d\), and \(\eta \in \R\).
\begin{enumerate}
  \item At every lag \(t \in \R\), the ordered normalized correlation \(C_{x,h}^L(t)\) converges along \(\mathcal{V}_d\) to a unique limit \(C_{x,h}(t)\), and its ordinary improper integral converges without an Abel regulator:
  \begin{equation}\label{eq:ordinary-gk}
    \lim_{M \to \infty} \int_0^M C_{x,h}(t)\,\dd t = \frac{1}{2} \sum_{j=0}^{d-1} x_j h_j.
  \end{equation}
  \item For every \(\omega \in \R\) and \(s > 0\),
  \begin{equation}\label{eq:real-vol}
    \lim_{L \to \infty} \int_0^\infty \ee^{-s t}\cos(\eta + \omega t)\,C_{x,h}^L(t)\,\dd t
    = \int_0^\infty \ee^{-s t}\cos(\eta + \omega t)\,C_{x,h}(t)\,\dd t.
  \end{equation}
  \item As \(M \to \infty\), the partial integrals \(\mathcal{H}_{x,h}(\eta, \omega; M)\) converge uniformly on \(\omega \in [0, 1/2]\) to a limit \(H_{x,h}(\eta, \omega)\). For every \(\omega \in [0, 1/2]\), removing the width \(s \downarrow 0\) recovers \(H_{x,h}(\eta, \omega)\), and sending \(\omega \downarrow 0\) recovers the exact DC conductivity tensor:
  \begin{align}
    \lim_{s \downarrow 0} \int_0^\infty \ee^{-s t}\cos(\eta + \omega t)\,C_{x,h}(t)\,\dd t
      &= H_{x,h}(\eta, \omega) \qquad (\omega \in [0, 1/2]), \label{eq:zero-width}\\
    \lim_{\omega \downarrow 0} H_{x,h}(\eta, \omega)
      &= \frac{\cos\eta}{2} \sum_{j=0}^{d-1} x_j h_j. \label{eq:freq-dc}
  \end{align}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:ordinary-freq} establishes the existence, continuity on \([0, 1/2]\), and DC limit of the real-frequency response directly from the microscopic dynamics, without assuming absolute integrability of \(C_{x,h}\) on \([0, \infty)\) or invoking a spectral-measure representation.

\section{Hydrodynamic Heat Diffusion}\label{sec:diffusion}

We now show that the same microscopic autonomous canonical lattice obeys both equilibrium diffusive scaling of the \emph{full} physical energy correlation (with zero frozen component, providing a deterministic counterpart to equilibrium energy diffusion in conservative-noise oscillator chains~\cite{os2013}) and macroscopic nonequilibrium heat diffusion and Fourier currents starting from exact local Gibbs preparations (with vanishing stretch flux, contrasting with coupled stretch--energy parabolic systems in velocity-flip chains~\cite{simon2013}), with the thermodynamic limit taken before the diffusive scaling parameter \(R \to \infty\). Here \(R > 0\) is an external macroscopic observation and preparation length scale, independent of the torus side lengths \(L_j\).

\subsection{Equilibrium heat kernel}\label{subsec:diff-kernel}

After completing any encounter already open at \(t = 0\), an intracell encounter equates the conditional means of \(p_{i,A}\) and \(p_{i,B}\), and the subsequent intercell encounter followed by the next intracell encounter averages each cell's mean energy along axis \(j\) by the kernel \((1, 2, 1)/4\), whose Fourier symbol is
\begin{equation}\label{eq:symbol}
  \widehat{P}_j(k_j) = \frac{1}{4}\bigl(2 + \ee^{\ii k_j} + \ee^{-\ii k_j}\bigr)
  = \cos^2\!\left(\frac{k_j}{2}\right)
  = 1 - \frac{k_j^2}{4} + O(k_j^4).
\end{equation}
Because every axis \(0 \le j < d\) appears exactly once per unit scattering period, the effective thermal diffusivity is \(1/4\) in every coordinate direction, matching the Einstein relation \(D_{\mathrm{th}} = \kappa_{\mathrm{th}}^{\mathrm{open}} / c_V = (1/2) / 2 = 1/4\).

To turn~\eqref{eq:symbol} into a rigorous convergence proof in the presence of non-uniform clock heights \(a_i\), we organize the backward conditional expectation into a finite stopping-time binary tree whose leaves terminate within time \(3\) of the initial section \(t_{\mathrm{initial}}\). Writing \(n = a_x + k/d - t_{\mathrm{initial}}\) for the elapsed microscopic time at the root (at site \(x\) and layer \(k\)), the function \(f(m, y) = \abs{y - x}^2 + m/2\) is harmonic for the backward recursion, where \(m \in \Z\) is the current integer encounter-layer index; this yields \(\E[\abs{Y - x}^2] \le 2 n\), while the axis step counts \(N_j\) deviate from \(n\) by at most \(\abs{a_Y - a_x} + 5\). For any fixed \(\xi \in \R^d\) and all sufficiently large \(R\) (so that \(\cos^2(\xi_j/(2R)) > 0\)), setting \(c_j = -\log[\cos^2(\xi_j/(2R))]\) produces the exact compensated plane-wave martingale identity \(\E[\exp(\sum_j c_j N_j)\,\ee^{\ii \langle \xi, Y_R/R \rangle}] = \ee^{\ii \langle \xi, x_R/R \rangle}\). Whenever \(x_R/R \to x_\star\) and \(n_R/R^2 \to \tau \ge 0\), removing the compensation gives convergence of the characteristic function \(\E[\ee^{\ii \langle \xi, Y_R/R \rangle}]\) to \(\ee^{\ii \langle \xi, x_\star \rangle - \norm{\xi}^2 \tau/4}\), and L\'evy's continuity theorem then yields weak convergence \(Y_R/R \Rightarrow x_\star + \sqrt{\tau/2}\,Z\) (\(Z \sim \mathcal{N}(0, I_d)\)).

For the connected equilibrium full-energy structure factor at wave vector \(k \in \R^d\) (using \(\widehat{i}/0 \coloneqq 0\) when \(R = 0\)),
\begin{equation}\label{eq:spectrum}
  S_L(T, R, t; k)
  = \frac{1}{T^2} \sum_{i \in \Lambda_L} \ee^{-\ii \langle \widehat{i}/R, k \rangle}\,
    \Cov_{\nu_L \otimes \mathrm{eq}_T}\bigl(e_0(0), e_i(t)\bigr),
\end{equation}
a fixed height field \(a\) breaks microscopic translation invariance, so a forward impulse at \(i = 0\) cannot simply be shifted to the initial test function. Instead, we exploit the self-adjointness of every pairwise averaging and partial-pulse matrix to reverse the chronological product: for \(d \in \{1, 2\}\), the time-reversed product equals the backward averaging evolution for the reflected height field \(a'_i = -a_i - 1/d\) (matching encounter slot congruences modulo \(2d\)), without requiring the microscopic scattering map \(\Phi\) to be self-inverse. Separating the overlapping-collar range \(0 \le t \le 2\varepsilon\) from \(t > 2\varepsilon\), and establishing continuity of the finite-layer backward kernel in relative heights, gives both nested and separately iterated convergence.

\begin{theorem}[Equilibrium full-energy heat kernel]\label{thm:kernel}
Let \(d \in \{1, 2\}\), \(T > 0\), \(\tau \ge 0\), and \(k \in \R^d\).
\begin{enumerate}
  \item For every fixed \(R \in \R\) and every fixed \(t \ge 0\) (including \(t = 0\)), the inner thermodynamic limit
  \begin{equation}\label{eq:bulk-heat}
    S_\infty(T, R, t; k) = \lim_{L \to \infty} S_L(T, R, t; k)
  \end{equation}
  exists along \(\mathcal{V}_d\), and on the diffusive scale \(t = R^2 \tau\),
  \begin{equation}\label{eq:iterated-kernel}
    \lim_{R \to \infty} S_\infty(T, R, R^2 \tau; k)
    = 2 \exp\!\left(-\frac{\norm{k}^2 \tau}{4}\right).
  \end{equation}
  \item In particular, for every \(\varepsilon > 0\), for all sufficiently large \(R\) and (given \(R\)) all sufficiently large periodic tori \(\Lambda_L\) in \(\mathcal{V}_d\),
  \begin{equation}\label{eq:nested-kernel}
    \left\lvert S_L(T, R, R^2 \tau; k) - 2 \exp\!\left(-\frac{\norm{k}^2 \tau}{4}\right) \right\rvert \le \varepsilon.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (8.10,5.55);

  \fill[coldfill!70]
    (1.10,0.95)
    -- plot[domain=0:3.5,samples=80] ({1.10 + 2.00*\x},{0.95 + 4.00*exp(-\x*\x/4)})
    -- (8.10,0.95) -- cycle;

  \draw[subgray,densely dotted,line width=1.15pt] (1.10,4.95) -- (8.10,4.95);
  \foreach \kv in {0.5, 1.5, 2.5, 3.2} {
    \draw[subgray,fill=white,line width=0.75pt] ({1.10 + 2.00*\kv},4.95) circle (1.7pt);
  }

  \draw[coldink,line width=1.45pt,domain=0:3.5,samples=80]
    plot ({1.10 + 2.00*\x},{0.95 + 4.00*exp(-\x*\x/4)});
  \foreach \kv in {0.5, 1.5, 2.5} {
    \fill[coldink] ({1.10 + 2.00*\kv},{0.95 + 4.00*exp(-\kv*\kv/4)}) circle (1.9pt);
  }

  \draw[accentred,dashed,line width=1.35pt,domain=0:3.5,samples=80]
    plot ({1.10 + 2.00*\x},{0.95 + 4.00*exp(-\x*\x)});
  \foreach \kv in {0.5, 1.0, 1.5} {
    \fill[accentred] ({1.10 + 2.00*\kv - 0.055},{0.95 + 4.00*exp(-\kv*\kv) - 0.055})
      rectangle ({1.10 + 2.00*\kv + 0.055},{0.95 + 4.00*exp(-\kv*\kv) + 0.055});
  }

  \fill[black] (1.10,4.95) circle (2.2pt);

  \draw[subgray,densely dotted,line width=1.15pt] (4.82,4.46) -- (5.34,4.46);
  \draw[subgray,fill=white,line width=0.75pt] (5.08,4.46) circle (1.7pt);
  \node[anchor=west,font=\scriptsize] at (5.42,4.46) {\(\tau = 0\) (\(S \equiv 2\))};

  \draw[coldink,line width=1.45pt] (4.82,3.98) -- (5.34,3.98);
  \fill[coldink] (5.08,3.98) circle (1.9pt);
  \node[anchor=west,font=\scriptsize] at (5.42,3.98) {\(\tau = 1\)};

  \draw[accentred,dashed,line width=1.35pt] (4.82,3.50) -- (5.34,3.50);
  \fill[accentred] (5.025,3.445) rectangle (5.135,3.555);
  \node[anchor=west,font=\scriptsize] at (5.42,3.50) {\(\tau = 4\)};

  \node[anchor=west,font=\scriptsize,text=subgray,align=left] at (4.82,2.85)
    {Zero static floor};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.20,5.47) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (8.10,5.55);

\foreach \kv/\lbl in {0/{0}, 0.5/{0.5}, 1/{1.0}, 1.5/{1.5}, 2/{2.0}, 2.5/{2.5}, 3/{3.0}, 3.5/{3.5}} {
  \pgfmathsetmacro{\tx}{1.10 + 2.00*\kv}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.55) -- (\tx,5.42);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lbl\)};
}
\node[font=\footnotesize] at (4.60,0.22) {Macroscopic wave number \(\norm{k}\)};

\foreach \sv/\lbl in {0/{0}, 0.5/{0.5}, 1/{1.0}, 1.5/{1.5}, 2/{2.0}} {
  \pgfmathsetmacro{\ty}{0.95 + 2.00*\sv}
  \draw[black,line width=0.6pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.6pt] (8.10,\ty) -- (7.97,\ty);
  \node[left=2pt,font=\scriptsize] at (1.10,\ty) {\(\lbl\)};
}
\foreach \sv in {0.25, 0.75, 1.25, 1.75, 2.25} {
  \pgfmathsetmacro{\ty}{0.95 + 2.00*\sv}
  \draw[black,line width=0.45pt] (1.10,\ty) -- (1.17,\ty);
  \draw[black,line width=0.45pt] (8.10,\ty) -- (8.03,\ty);
}
\node[rotate=90,font=\footnotesize] at (0.18,3.25) {Heat kernel \(S_\infty(k, \tau) = 2\ee^{-\norm{k}^2\tau/4}\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.45,5.56) {(b)};
\node[anchor=west,font=\scriptsize\bfseries,text=subgray] at (9.10,5.44)
  {Oriented 2D flux segment \(\Gamma\)};

\begin{scope}[shift={(9.20,1.72)},scale=0.95]
  \foreach \ix in {0,1,2,3,4} {
    \draw[subgray!35,line width=0.5pt] (\ix,0) -- (\ix,3.2);
  }
  \foreach \iy in {0,1,2,3} {
    \draw[subgray!35,line width=0.5pt] (0,\iy) -- (4.15,\iy);
  }

  \draw[coldink,line width=1.65pt,->] (1,1) -- (1.96,1);
  \draw[coldink,line width=1.65pt,->] (2,2) -- (2.96,2);

  \draw[accentred,line width=1.65pt,->] (1,1) -- (1,0.04);
  \draw[accentred,line width=1.65pt,->] (2,2) -- (2,1.04);
  \draw[accentred,line width=1.65pt,->] (3,3) -- (3,2.04);

  \foreach \ix in {0,1,2,3,4} {
    \foreach \iy in {0,1,2,3} {
      \fill[subgray!85] (\ix,\iy) circle (1.3pt);
    }
  }

  \draw[black,line width=1.25pt] (0.55,0.45) -- (3.45,2.625);
  \fill[black] (0.55,0.45) circle (2.3pt);
  \draw[black,fill=white,line width=0.9pt] (3.45,2.625) circle (2.3pt);
  \node[anchor=east,font=\scriptsize] at (0.46,0.48) {\(R p\)};
  \node[anchor=west,font=\scriptsize] at (3.55,2.63) {\(R\Gamma(\ell)\)};

  \draw[black,line width=0.95pt,->] (2.30,1.76) -- (2.82,1.07);
  \node[anchor=west,font=\scriptsize\bfseries] at (2.86,1.08) {\(\nu\)};
  \draw[black,line width=0.85pt,->] (0.55,0.45) -- (1.18,0.92);
  \node[anchor=south east,font=\scriptsize] at (0.98,0.90) {\(t_\Gamma\)};

  \draw[coldink,line width=1.5pt,->] (0.20,-0.46) -- (0.72,-0.46);
  \node[anchor=west,font=\scriptsize,text=coldink] at (0.82,-0.46)
    {Horizontal crossing (\(j = 0,\; \sigma = +1\))};

  \draw[accentred,line width=1.5pt,->] (0.46,-0.68) -- (0.46,-1.12);
  \node[anchor=west,font=\scriptsize,text=accentred] at (0.82,-0.90)
    {Vertical crossing (\(j = 1,\; \sigma = -1\))};
\end{scope}
\end{tikzpicture}
\caption{Diffusive equilibrium heat kernel and macroscopic two-dimensional cut geometry. (a) Exact limiting connected equilibrium energy structure factor (divided by \(T^2\)), \(S_\infty(k, \tau) = 2\exp(-\norm{k}^2 \tau / 4)\), versus wave number \(\norm{k}\) at \(\tau = 0\) (dotted gray, open circles), \(\tau = 1\) (solid blue, filled circles), and \(\tau = 4\) (dashed red, filled squares), establishing diffusivity \(1/4\), full diffusing amplitude \(2\), and zero static floor (Theorem~\ref{thm:kernel}). (b) Oriented finite half-open segment \(\Gamma(s) = p + s\,t_\Gamma\) (\(s \in [0, \ell)\), filled start point, open endpoint, unit normal \(\nu\) with \(\nu_0 > 0 > \nu_1\) and tangent \(t_\Gamma = (-\nu_1, \nu_0)\)) drawn in microscopic lattice units \(R\Gamma([0, \ell)) \subset \R^2\) on \(\Z^2\). Highlighted blue horizontal arrows (\(\sigma_0 = +1\)) and red vertical arrows (\(\sigma_1 = -1\)) point in the signed normal crossing orientation \(\sigma_j e_j\) for the exact injective crossing set entering Theorem~\ref{thm:hydro}(4).}
\label{fig:diffusion}
\end{figure}

\subsection{Local Gibbs hydrodynamics}\label{subsec:diff-hydro}

Let \(T_0 : \R^d \to \R\) be a bounded continuous initial temperature profile, and define its Gaussian heat convolution
\begin{equation}\label{eq:theta-def}
  \Theta(x, \tau) = \E\bigl[T_0(x + \sqrt{\tau/2}\,Z)\bigr],
  \qquad Z \sim \mathcal{N}(0, I_d),
\end{equation}
where for \(\tau \le 0\) the square root vanishes so \(\Theta(x, \tau) = T_0(x)\). For \(\tau > 0\), the law of \(x + \sqrt{\tau/2}\,Z\) has density \((\pi\tau)^{-d/2}\exp(-\norm{y - x}^2/\tau)\).

\begin{theorem}[Classical heat equation]\label{thm:heat-eq}
For every bounded continuous \(T_0 : \R^d \to \R\) and every \(x \in \R^d\):
\begin{enumerate}
  \item \(\Theta(x, 0) = T_0(x)\), the map \((x, \tau) \mapsto \Theta(x, \tau)\) is jointly continuous on \(\R^d \times \R\), and whenever \(T_0(\R^d) \subset [a, b]\), one has \(\Theta(x, \tau) \in [a, b]\) for every \(\tau \in \R\).
  \item For every \(\tau > 0\), all first and second spatial partial derivatives \(\partial_j \Theta(x, \tau)\) and \(\partial_j^2 \Theta(x, \tau)\) exist, and \(\Theta\) solves the classical heat equation with diffusivity \(1/4\):
  \begin{equation}\label{eq:heat-pde}
    \partial_\tau \Theta(x, \tau) = \frac{1}{4}\sum_{j=0}^{d-1} \partial_j^2 \Theta(x, \tau).
  \end{equation}
\end{enumerate}
\end{theorem}

Now impose \(0 < m \le T_0(x) \le U < \infty\) and a global Lipschitz bound \(\abs{T_0(x) - T_0(y)} \le K\norm{x - y}\) (\(K \ge 0\)). On each torus \(\Lambda_L\) (\(L_j \ge 3\)) and macroscopic scale \(R > 0\), sample \(P_i = T_0(\widehat{i}/R)\) and prepare the system in the exact local Gibbs law \(\mu_{L,R}^{T_0}\) of Theorem~\ref{thm:flow}(3) (paired with independent uniform oscillator phases \(\mu_{L,R}^{T_0,\mathrm{rot}} = \mu_{L,R}^{T_0} \otimes \mathrm{Unif}(0,1)^{\Lambda_L}\) when evaluating stretch displacements). Define the time-integrated temperature gradient
\begin{equation}\label{eq:Vgrad}
  \partial_j V_\tau(x) = \int_0^\tau \partial_j \Theta(x, s)\,\dd s,
\end{equation}
the integrated bond heat currents \(Q_{i,j}(t) = \int_0^t j_{i,j}(u)\,\dd u\), and the oscillator displacement increments \(\Delta X_i(R, \tau, \sigma) = \int_{R^2 \tau}^{R^2 \sigma} \dot{X}_i(u)\,\dd u\).

To measure the macroscopic two-dimensional heat flux across an arbitrary oriented finite half-open segment \(\Gamma = (p, \nu, \ell)\) with start point \(p \in \R^2\), unit normal \(\nu \in \R^2\) (\(\norm{\nu} = 1\)), length \(\ell \ge 0\), and unit tangent \(t_\Gamma = (-\nu_1, \nu_0)\) (\(\Gamma(s) = p + s\,t_\Gamma\), \(s \in [0, \ell)\)), define the crossing orientation \(\sigma_j = \sgn(\nu_j) \in \{-1, +1\}\) when \(\nu_j \ne 0\). An oriented lattice bond \((i, j, 1)\) (\(i \in \Z^2\), \(j \in \{0, 1\}\)) \emph{crosses} \(\Gamma\) at scale \(R > 0\) if \(\nu_j \ne 0\) and there exists \(s \in [0, \ell)\) such that the transverse coordinate hits the integer line \(R\,\Gamma_{1-j}(s) = i_{1-j}\) while the longitudinal coordinate satisfies the half-open tie-breaking rule \(i_j \le R\,\Gamma_j(s) < i_j + 1\) when \(\nu_j > 0\), and \(i_j < R\,\Gamma_j(s) \le i_j + 1\) when \(\nu_j < 0\) (selecting the bond on the normal side of any lattice vertex; Figure~\ref{fig:diffusion}(b)). Indexing the transverse intersections explicitly by \(n = 0, \dots, N_j(\Gamma, R) - 1\) yields an explicit enumeration of crossed bond origins \(i_n(\Gamma, R, j) \in \Z^2\), defining the rescaled surface heat flux and stretch flux
\begin{align}
  \mathcal{Q}_{\Gamma,\tau}^{R,L}
    &= \frac{1}{R^2}\sum_{j : \nu_j \ne 0} \sigma_j \sum_{n=0}^{N_j(\Gamma, R) - 1}
       Q_{\mathrm{red}_L(i_n(\Gamma, R, j)),\, j}(R^2 \tau), \label{eq:cut-heat}\\
  \mathcal{X}_{\Gamma,\tau,\sigma}^{R,L}
    &= \frac{1}{R^2}\sum_{j : \nu_j \ne 0} \sigma_j \sum_{n=0}^{N_j(\Gamma, R) - 1}
       \Delta X_{\mathrm{red}_L(i_n(\Gamma, R, j))}(R, \tau, \sigma). \label{eq:cut-stretch}
\end{align}

We say that a family of observables \(F_{R,L}\) converges to \(y \in \R\) in \emph{volume-first mean square} under \(\mu_{L,R}^{T_0}\) if for every \(\varepsilon > 0\), for all sufficiently large \(R\), and (given \(R\)) for all sufficiently large tori \(\Lambda_L\) in \(\mathcal{V}_d\), \(F_{R,L} \in L^2(\mu_{L,R}^{T_0})\) and \(\E_{\mu_{L,R}^{T_0}}[(F_{R,L} - y)^2] \le \varepsilon\).

Pulling the local Gibbs integration back to the section at \(t = -\varepsilon\), block replacement yields explicit finite-volume initial mean errors \(O(K/R)\) (on dependency neighborhoods that do not wrap across periodic boundaries) and sparse covariance matrices (at most two nonzero entries per row), whose variance bounds propagate linearly across observation times \(t = 0\) or \(t \ge 2\varepsilon\): setting \(C(m, U) = 12 U^4 / m^2\), for any real bond weights \(c_b\), \(\Var(\sum_b c_b Q_b(t) \mid a) \le 4 C(m, U)(t + 13)\sum_b c_b^2\). To convert macroscopic secants of \(V_\tau\) into single-bond differences without assuming spatial smoothness of the microscopic height field, we couple two delayed one-dimensional random walks whose separation \(n\) moves symmetrically to \(n \pm 1\): if a bounded function \(f\) and an auxiliary bounded function \(g\) satisfy the approximate harmonic relation \(\norm{g - P_j f}_\infty \le C_0\) together with either \(g = f\) (in \(d = 1\)) or the alternating-axis relation \(\norm{f - P_{j'} g}_\infty \le C_0\) for some axis \(j'\) (in \(d = 2\)), then the oscillation \(w(n) = \sup_x \abs{f(x + n e_j) - f(x)}\) satisfies \(N w(1) \le 2\norm{f}_\infty + 4 C_0 N^2\), showing that rescaled single-bond differences converge uniformly on every fixed bounded macroscopic observation region to \(\partial_j V_\tau\). In one dimension, for \(R \ge 1\) and any torus large enough that the \(N = \lceil R \rceil\)-site averaging interval does not wrap, integrating the continuity equation~\eqref{eq:continuity} bounds the height-conditional variance of the rescaled flux \(Q/R\) by \(16 C(m, U)(\tau + 21)/R\); for stretch displacements, the envelope \(\abs{X_i} \le \sqrt{e_{i,B}/\pi}\) yields a second-moment bound proportional to \((\sum_\alpha \abs{c_\alpha})^2\) uniformly over all tori and bounded continuous profiles.

\begin{theorem}[Local Gibbs hydrodynamic limit]\label{thm:hydro}
Let \(d \in \{1, 2\}\), let \(0 < m \le U\), and let \(\tau \ge 0\). For parts (1)--(4), let \(T_0 : \R^d \to [m, U]\) be bounded continuous and Lipschitz with constant \(K \ge 0\).
\begin{enumerate}
  \item \emph{Joint full-energy diffusion.} For any finite index set \(I\), nonnegative times \((\tau_\alpha)_{\alpha \in I}\), and continuous compactly supported tests \(\psi_\alpha : \R^d \to \R\), for every \(\varepsilon > 0\), for all sufficiently large \(R\) and (given \(R\)) all sufficiently large \(\Lambda_L \in \mathcal{V}_d\), the empirical energy densities satisfy simultaneously for all \(\alpha \in I\):
  \begin{equation}\label{eq:hydro-density}
    \E_{\mu_{L,R}^{T_0}}\!\left[\left(\frac{1}{R^d}\sum_{i \in \Lambda_L} \psi_\alpha(\widehat{i}/R)\,e_i(R^2 \tau_\alpha)
      - 2\int_{\R^d} \psi_\alpha(x)\,\Theta(x, \tau_\alpha)\,\dd x\right)^2\right] \le \varepsilon.
  \end{equation}
  \item \emph{Distributed Fourier current.} For every continuous compactly supported \(\psi : \R^d \to \R\) and axis \(0 \le j < d\), the rescaled integrated heat current converges in volume-first mean square:
  \begin{equation}\label{eq:hydro-dist}
    \frac{1}{R^{d+1}}\sum_{i \in \Lambda_L} \psi(\widehat{i}/R)\,Q_{i,j}(R^2 \tau)
    \longrightarrow -\frac{1}{2}\int_{\R^d} \psi(x)\,\partial_j V_\tau(x)\,\dd x,
  \end{equation}
  while for every \(\sigma \ge 0\) the corresponding stretch flux \(R^{-d-1}\sum_i \psi(\widehat{i}/R)\Delta X_i(R, \tau, \sigma)\) converges to \(0\) in volume-first mean square under \(\mu_{L,R}^{T_0,\mathrm{rot}}\).
  \item \emph{Single-bond Fourier law in one dimension.} When \(d = 1\) and \(p : \R \to \Z\) satisfies \(p(R)/R \to v \in \R\),
  \begin{equation}\label{eq:hydro-bond}
    \frac{1}{R}\,Q_{\mathrm{red}_L(p(R)),\,0}(R^2 \tau)
    \longrightarrow -\frac{1}{2}\partial_0 V_\tau(v)
  \end{equation}
  in volume-first mean square, while for every \(\sigma \ge 0\) and \(\varepsilon > 0\), for all sufficiently large \(R\), all tori \(\Lambda_L\) (\(L \ge 3\)), and all sites \(i \in \Lambda_L\), \(\E_{\mu_{L,R}^{T_0,\mathrm{rot}}}[(R^{-1}\Delta X_i(R, \tau, \sigma))^2] \le \varepsilon\).
  \item \emph{Oriented finite-segment Fourier law in two dimensions.} When \(d = 2\), for every oriented segment \(\Gamma = (p, \nu, \ell)\) and every \(R > 0\) and \(j \in \{0, 1\}\), the enumeration \(n \mapsto i_n(\Gamma, R, j)\) is injective and enumerates precisely the lattice bonds crossing \(\Gamma\). Moreover,
  \begin{equation}\label{eq:hydro-cut}
    \mathcal{Q}_{\Gamma,\tau}^{R,L}
    \longrightarrow -\frac{1}{2}\int_0^\ell \sum_{j=0}^{1} \nu_j\,\partial_j V_\tau(\Gamma(s))\,\dd s
  \end{equation}
  in volume-first mean square, while for every \(\sigma \ge 0\) and \(\varepsilon > 0\), \(\E_{\mu_{L,R}^{T_0,\mathrm{rot}}}[(\mathcal{X}_{\Gamma,\tau,\sigma}^{R,L})^2] \le \varepsilon\) for all sufficiently large \(R\) and \emph{all} periodic tori \(\Lambda_L\) (\(L_j \ge 3\)).
  \item \emph{Uniform vanishing of stretch flux (no Lipschitz hypothesis).} For every \(0 < m \le U\), \(C \in \R\), \(\tau, \sigma \ge 0\), and \(\varepsilon > 0\), for all sufficiently large \(R\), \emph{all} bounded continuous profiles \(T_0 : \R^d \to [m, U]\), \emph{all} tori \(\Lambda_L\), and \emph{all} finite signed coefficient families \((c_\alpha, i_\alpha)_{\alpha \in S}\) satisfying \(\sum_{\alpha \in S} \abs{c_\alpha} \le C/R\),
  \begin{equation}\label{eq:uniform-stretch}
    \E_{\mu_{L,R}^{T_0,\mathrm{rot}}}\!\left[\left(\sum_{\alpha \in S} c_\alpha\,\Delta X_{i_\alpha}(R, \tau, \sigma)\right)^2\right] \le \varepsilon.
  \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Iterated volume-first limits}\label{subsec:diff-iterated}

Theorem~\ref{thm:hydro} holds for arbitrary uncut uniformly positive bounded Lipschitz profiles \(0 < m \le T_0 \le U\) without asserting uniqueness of the fixed-\(R\) angular Gibbs state on \(\Z^d\). When \(T_0 - b\) has compact support for some constant \(b \in [m, U]\), however, we prove that the inner thermodynamic limit of the mean-square error exists \emph{separately} at every fixed \(R > 0\) and then vanishes as \(R \to \infty\).

The key step is an exact exterior factorization without unphysical resets of the height measure. Fix \(R > 0\), write \(T_i = T_0(i/R)\) and \(H = \{i \in \Z^d : T_i \ne b\}\) (contained in some Euclidean ball of radius \(B R\) since \(T_0 - b\) is compactly supported), and choose a finite lattice neighborhood \(D \subset \Z^d\) containing \(H\), the dependency region of the perturbed initial energies \(\sum_{i \in H} (b^{-1} - T_i^{-1}) e_i(0)\), and the finite dependency cone of the observable up to time \(R^2 \tau\). On every periodic torus \(\Lambda_L\) large enough that \(L_j > 2\max_{v \in D}\abs{v_j}\) for all \(j\) (ensuring that coordinatewise reduction \(\mathrm{red}_L\) is injective on \(D\) and that centered representatives \(\widehat{\mathrm{red}_L(v)} = v\) recover the perturbation support faithfully), we split the log-weight as
\begin{align}
  \log w &= h_D - (b^{-1} - U^{-1})\sum_{v \in \Lambda_L \setminus \mathrm{red}_L(D)}(p_{v,A} + p_{v,B}), \nonumber\\
  h_D &\coloneqq \sum_{i \in H} (b^{-1} - T_i^{-1}) e_{\mathrm{red}_L(i)}(0)
    - (b^{-1} - U^{-1})\sum_{i \in D}(p_{\mathrm{red}_L(i),A} + p_{\mathrm{red}_L(i),B}). \label{eq:log-split}
\end{align}
Because zeroing all momenta outside \(D\) leaves \(h_D\) unchanged while preserving non-negativity of all port energies, one has \(h_D \le 0\) almost surely; hence \(C(h_D) = \exp(\min(h_D, 0)) \in (0, 1]\) equals \(\ee^{h_D}\) almost surely and has a strictly positive thermodynamic mean. Factorizing the independent exterior momenta cancels the second term of~\eqref{eq:log-split} identically between numerator and denominator, reducing the mean-square error to \(\E_U[C(h_D) (F - y)^2]/\E_U[C(h_D)]\), whose numerator and denominator both converge along \(\mathcal{V}_d\) via finite-window local comparison.

For a general uncut bounded continuous profile \(T_0 : \R^d \to [m, U]\) and any base temperature \(b \in [m, U]\), we further construct a smooth width-\(1\) cutoff regularization \(A_R(x) = b + f_R(x)(T_0(x) - b)\) with \(f_R \in C^\infty(\R^d, [0, 1])\) equal to \(1\) on \(\norm{x} \le R^2\) and \(0\) on \(\norm{x} \ge R^2 + 1\) for all \(R \ge 1\). When \(T_0\) is also Lipschitz, the macroscopic observation cone plus a one-lattice buffer layer lies inside \(\norm{x} \le R^2\) for all sufficiently large \(R\), so the regularized preparations admit exact inner thermodynamic limits at every fixed \(R > 0\) while converging as \(R \to \infty\) to the \emph{uncut} limiting heat density and Fourier fluxes of \(T_0\).

\begin{theorem}[Iterated thermodynamic limits]\label{thm:iterated}
Let \(d \in \{1, 2\}\), let \(0 < m \le b \le U\), and let \(T_0 : \R^d \to [m, U]\) be bounded and continuous.
\begin{enumerate}
  \item \emph{Smooth cutoff regularizations (no Lipschitz hypothesis).} Without assuming compact support or a Lipschitz bound on \(T_0\), there exists a family \(R \mapsto A_R\) of bounded continuous profiles taking values in \([m, U]\) with \(A_R - b\) compactly supported for every \(R \in \R\), such that for every \(R \ge 1\), \(A_R(x) = b + f_R(x)(T_0(x) - b)\) for some \(f_R \in C^\infty(\R^d, [0, 1])\) with \(f_R \equiv 1\) on \(\{\norm{x} \le R^2\}\) and \(f_R \equiv 0\) on \(\{\norm{x} \ge R^2 + 1\}\).
  \item \emph{Compact perturbations.} Assume \(T_0\) is Lipschitz with constant \(K \ge 0\), \(\tau \ge 0\), and \(T_0 - b\) has compact support. Then for each of the four observables \(F_{R,L}\) in Theorem~\ref{thm:hydro}(1)--(4) (empirical energy density and distributed current for continuous compactly supported \(\psi\), single 1D bond for \(p(R)/R \to v\), and arbitrary oriented 2D segment \(\Gamma\)) with corresponding macroscopic target \(y\), there exists a function \(w : \R \to \R\) such that
  \begin{equation}\label{eq:iterated-err}
    \forall R > 0,\quad \lim_{L \to \infty} \E_{\mu_{L,R}^{T_0}}\bigl[(F_{R,L} - y)^2\bigr] = w(R),
    \qquad \text{and} \qquad
    \lim_{R \to \infty} w(R) = 0.
  \end{equation}
  \item \emph{Ordered limits under smooth cutoffs.} Assume \(T_0\) is Lipschitz with constant \(K \ge 0\) and \(\tau \ge 0\). For \emph{every} cutoff family \(A_R\) satisfying part~(1) and each of the four observables \(F_{R,L}\) above with the \emph{uncut} macroscopic limit \(y\) of \(T_0\), the exact iterated error limit~\eqref{eq:iterated-err} holds under \(\mu_{L,R}^{A_R}\): the inner thermodynamic limit \(w(R) = \lim_{L \to \infty} \E_{\mu_{L,R}^{A_R}}[(F_{R,L} - y)^2]\) exists for every \(R > 0\) and satisfies \(\lim_{R \to \infty} w(R) = 0\).
\end{enumerate}
\end{theorem}

\section{Discussion}\label{sec:discussion}

\subsection{Mechanism of normal conduction}\label{subsec:disc-mechanism}

In standard one- and two-dimensional anharmonic lattices whose interactions depend only on interparticle coordinate differences, total lattice momentum is conserved alongside total energy and stretch. The resulting acoustic sound modes couple quadratically to heat currents and generate persistent long-time correlation tails: nonlinear fluctuating hydrodynamics predicts a \(t^{-2/3}\) decay of the heat-mode current correlation in generic one-dimensional anharmonic chains (with distinct exponents such as \(t^{-1/2}\) in special even-potential zero-pressure symmetry classes and \(t^{-3/5}\) in kinetic analyses of the FPU-\(\beta\) chain)~\cite{llp2003,dhar2008,ls2008,spohn2014}, momentum-conserving conservative-noise unpinned harmonic lattices exhibit an exact \(t^{-d/2}\) tail~\cite{bbo2009}, and two-dimensional anharmonic lattices show numerical and mode-coupling evidence for logarithmically divergent thermal conductivity~\cite{ll2000,llp2003,dhar2008}. On the other hand, deterministic models that introduce an external clock reservoir or frozen structural energy generically trap a finite fraction of the specific heat in static degrees of freedom, preventing the full physical energy from diffusing.

The autonomous canonical lattice constructed here resolves both tensions simultaneously through three tightly coupled physical features:
\begin{enumerate}
  \item \emph{Zero static heat capacity without sacrificing autonomy.} The conjugate momenta \(p_{i,A}\) of the cell clocks \(\theta_i = -a_i \bmod 2\) and \(p_{i,B}\) of the local oscillators \(\varphi_i \bmod 1\) enter the Hamiltonian \(H = \sum_i(p_{i,A} + p_{i,B})\) symmetrically and both participate in every scattering cycle. Meanwhile, the static canonical pairs \((l_b, r_b)\) encode the nearest-neighbor height constraint \(\abs{a_{i+e_j} - a_i} < 1/64\) purely through Liouville phase-space volume~\eqref{eq:static-rect} without contributing to \(H\). As a result, the heat capacity per cell is \(c_V = 2\) with zero static component (Theorem~\ref{thm:fluctuations}), and the entire equilibrium structure factor amplitude \(2\) decays diffusively as \(2\exp(-\norm{k}^2\tau/4)\) (Theorem~\ref{thm:kernel}).
  \item \emph{Deterministic canonical scattering without hidden noise or momentum conservation.} Unlike stochastic exchange chains~\cite{kmp1982,bo2005,os2013,simon2013} and discrete-time coupled hyperbolic map lattices at small \(\ell^1\) energy in \(d \ge 2\)~\cite{bk2013}, our continuous-time autonomous canonical flow operates at arbitrary positive Gibbs temperature \(T > 0\) in both \(d = 1\) and \(d = 2\), and every encounter reuses the same finite-dimensional canonical pair \((u_e, v_e) \in (0, 1)^2\) via the reversible symplectic map~\eqref{eq:scatter}. The dyadic telescoping weights~\eqref{eq:row-length} match the first two uniform-redistribution moments identically, while the contraction factor \(\ell < 1/2\) shrinks discrepancies in the internal coordinates exponentially along trajectories (in \(v_e\) forward in time and in \(u_e\) backward in time), ruling out any extra conserved quantity beyond \(H\) and static zero-current environmental coordinates (Theorems~\ref{thm:first-integrals} and~\ref{thm:fluctuations}).
  \item \emph{Decoupling of real mechanical stretch currents.} Although each cell carries a genuine real canonical oscillator \((X_i, P_i)\) with \(\{X_i, P_j\} = \delta_{ij}\) whose radial amplitude \(\sqrt{e_{i,B}/\pi}\) is directly coupled to the diffusing energy, the uniform angular rotation \(\dot{\varphi}_i = 1\) makes every cross-correlation between \(J_h\) and arbitrary stretch compensations \(J_{\mathrm{st}}[c] = \frac{\dd}{\dd t}\sum_i c_i X_i\) vanish identically at all lags. Thus the multicomponent open-circuit Schur complement~\cite{bgeb2019} collapses cleanly onto zero compensation in both finite boxes and the thermodynamic limit: at every fixed \(s > 0\), zero limiting mean-square stretch strength \(B = 0\) is the unique optimal limiting strength (with strictly positive penalty \(B\widehat{v}(s)/T^2\) for every \(B > 0\)), while in the DC limit \(s \downarrow 0\) the compensation penalty vanishes for every finite \(B\) in harmony with the gauge invariance of DC conductivity under total-time-derivative flux shifts~\cite{emub2016} (Theorem~\ref{thm:open-min}).
\end{enumerate}

A notable conceptual consequence of Theorem~\ref{thm:hydro} is that Fourier's law holds not merely for spatially averaged macroscopic fields, but directly for the time-integrated physical heat flux across a \emph{single} microscopic bond in one dimension (equation~\eqref{eq:hydro-bond}) and across any oriented finite open segment of arbitrary slope in two dimensions (equation~\eqref{eq:hydro-cut}). In one dimension, for \(R \ge 1\) and sufficiently large tori (avoiding wrap-around), integrating the exact microscopic continuity equation~\eqref{eq:continuity} over \(\lceil R \rceil\) adjacent cells suppresses the height-conditional variance of the rescaled single-bond flux \(Q/R\) to \(O(1/R)\) (standard deviation \(O(R^{-1/2})\)) on the diffusive time scale \(R^2 \tau\) without introducing any ad hoc spatial smearing of the bond current itself.

\subsection{Open problems}\label{subsec:disc-open}

To delineate precisely what has and has not been proved, we record the explicit boundaries of the present results and the main open questions they frame:
\begin{itemize}
  \item \emph{Singular partition walls and globally smooth crystals.} The canonical scattering map~\eqref{eq:scatter} is defined on open tiles bounded by measure-zero dyadic partition walls, and the static edge rectangles degenerate at \(\abs{a_{i+e_j} - a_i} = 1/64\). While global two-sided completeness holds on a single full-measure regular set under every constant- and local-temperature Gibbs measure (Theorems~\ref{thm:flow} and~\ref{thm:manifold}), we make no claim for orbits hitting the singular walls, nor do we construct a globally smooth constant-mass potential-only crystal \(H = \sum_i p_i^2/2 + \sum_{\langle i,j\rangle} V(q_i - q_j) + \sum_i U(q_i)\) obeying Fourier's law~\cite{blr2000}.
  \item \emph{Structural stability under perturbations.} Whether normal diffusion, vanishing Drude weight, and finite open-circuit conductivity survive generic small Hamiltonian perturbations of the dyadic scattering map or weak coupling to additional anharmonic modes remains open.
  \item \emph{Boundary-driven nonequilibrium steady states and local Gibbsification.} All hydrodynamic theorems in Section~\ref{sec:diffusion} concern autonomous evolution from spatially varying local Gibbs initial ensembles on diverging periodic tori. Coupling finite lattices to boundary stochastic or deterministic heat reservoirs at unequal temperatures \(T_L \ne T_R\) to establish a stationary nonequilibrium state with linear temperature profile and heat flux \(J = -\kappa (T_R - T_L)/L\), as well as proving convergence of general nonlinear local observables at positive macroscopic time \(R^2 \tau\) to local Gibbs measures (propagation of local equilibrium beyond energy density and integrated currents), remains open.
  \item \emph{Fixed-scale angular Gibbs uniqueness and fine real-frequency asymptotics.} For arbitrary uncut uniformly positive bounded Lipschitz profiles \(0 < m \le T_0 \le U\), Theorem~\ref{thm:hydro} proves nested volume-first convergence and Theorem~\ref{thm:iterated} establishes separate inner volume limits for compact perturbations and smooth width-\(1\) cutoffs, without claiming uniqueness of a fixed-\(R\) angular Gibbs measure on \(\Z^d\) for general uncut non-constant \(T_0\). Likewise, Theorem~\ref{thm:ordinary-freq} establishes existence, continuity on \([0, 1/2]\), and the DC limit of the real-frequency boundary values directly without assuming a spectral-measure representation or establishing optimal \(O(\omega)\) asymptotics.
\end{itemize}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All forty public theorems underlying Theorems~\ref{thm:scattering}--\ref{thm:iterated} have been formally proved from first principles in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the standalone Apache-2.0 package \code{fourier-open-circuit-lean} (revision \code{b7b0143}, at \url{https://github.com/takkyu2/fourier-open-circuit-lean}; Zenodo \href{https://doi.org/10.5281/zenodo.25695952}{\nolinkurl{doi:10.5281/zenodo.25695952}}). No result from the mathematical-physics literature is assumed as an axiom, and no numerical approximation, floating-point computation, or external solver enters any proof. All forty comparison targets depend exclusively on Lean's three standard axioms: \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Theorem concordance}\label{subsec:app-concordance}

The standalone package contains 648 tracked files totaling 2,421,467 bytes (2.31~MiB), including 618 Lean \code{module} source files (49,731 physical lines): \code{Challenge.lean} (999 physical lines, 68,561 bytes), \code{Solution.lean} (496 lines, 32,202 bytes), 614 library modules under \code{Heat/} (longest \code{Heat/Specification.lean} at 776 lines), and two verification diagnostic modules \code{scripts/Inventory.lean} and \code{scripts/Interface.lean}. Every Lean file begins with \code{module} and lies well below the 10,000-line per-file cap.

The independent specification \code{Challenge.lean} imports only \code{Mathlib}, defines the microscopic model and observables in \code{PureHeat}, and states the forty targets in \code{PureHeat.Main} with exactly one intentional \code{:= by sorry} slot per target (matching \code{comparator.json}). The entry point \code{Solution.lean} never imports \code{Challenge.lean}, draws independent copies of the model definitions from \code{Heat/Specification.lean}, \code{Heat/ScaleSpecification.lean}, and \code{Heat/BulkModel.lean}, and proves all forty targets with zero \code{sorry} placeholders. Tables~\ref{tab:concordance-a} and~\ref{tab:concordance-b} map all forty targets in \code{comparator.json} order to the numbered theorems of Sections~\ref{sec:model}--\ref{sec:diffusion}.

\begin{table}[htbp]
\centering\footnotesize\renewcommand{\arraystretch}{1.04}
\caption{Concordance of comparison targets 1--20 in \code{Challenge.lean} and \code{Solution.lean} (namespace \code{PureHeat.Main}, \code{comparator.json} order) with the results of this paper.}
\label{tab:concordance-a}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.35cm}>{\raggedright\arraybackslash}p{2.55cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{PureHeat.Main.*}) & Paper result & Statement summary \\
\midrule
1 & \code{canonical_scattering} & Thm.~\ref{thm:scattering}(1)--(2) & Reversibility, energy conservation, Gibbs invariance, and \(C^\infty\) symplecticity of \(\Phi\) on regular open charts (part~(3) via \code{Heat/GateMoments.lean}, \code{Heat/Unfold.lean}) \\
2 & \code{complete_sections} & Thm.~\ref{thm:flow}(1) & Single full-measure safe set on countable lattices yielding global completeness across all admissible heights and real times \\
3 & \code{autonomous_flow} & Thm.~\ref{thm:flow}(2) & Equilibrium preservation at fixed admissible heights, \(e_{i,A}, e_{i,B} > 0\), exact continuity equation, and oscillator speed \(\dot{X}_i\) \\
4 & \code{gibbs_flow} & Thm.~\ref{thm:flow}(3) & Normalization of \(\nu_L\) and local Gibbs law \(\mu_{L,R}^{T_0}\), and almost-sure flow completeness under \(\mu_{L,R}^{T_0}\) \\
5 & \code{heat_capacity} & Thm.~\ref{thm:fluctuations}(1) & Pointwise \(\sum_i e_i(t) = H\), mean \(2VT\), and variance \(2VT^2\) for every height probability law \(\nu\) \\
6 & \code{open_constraints} & Thm.~\ref{thm:orthogonality}(1) & Fixed-height orthogonality to invariant observables, stretch decoupling, and \(\kappa_{L,a}^{\mathrm{open}} = \kappa_{L,a}\) \\
7 & \code{open_fourier} & Thm.~\ref{thm:laplace} & Unique lag and Laplace volume limits, \((35/2)\sqrt{s}\,\norm{h}^2\) rate on \((0, 1]\), \(\kopen = I_d/2\), and \(\Dopen = 0\) \\
8 & \code{diffusion} & Thm.~\ref{thm:hydro}(1) & Joint mean-square convergence of empirical energy densities at finitely many times \(\tau_\alpha \ge 0\) without cutoff \\
9 & \code{heat_equation} & Thm.~\ref{thm:heat-eq} & Joint continuity, range preservation, spatial second differentiability, and \(\partial_\tau\Theta = \frac{1}{4}\Delta\Theta\) on \(\tau > 0\) \\
10 & \code{structure_factor} & Thm.~\ref{thm:kernel}(2) & Nested volume-first convergence of connected equilibrium structure factor to \(2\exp(-\norm{k}^2\tau/4)\) for all \(\tau \ge 0\) \\
11 & \code{distributed_current} & Thm.~\ref{thm:hydro}(2) & Volume-first mean-square convergence of distributed heat current to \(-\frac{1}{2}\int\psi\,\partial_j V_\tau\) and vanishing stretch flux \\
12 & \code{bond_current} & Thm.~\ref{thm:hydro}(3) & Single-bond 1D Fourier law at \(p(R)/R \to v\) and box-uniform vanishing of single-site stretch flux \\
13 & \code{crossings} & Thm.~\ref{thm:hydro}(4) & Injectivity of transverse enumeration and exact equivalence with the geometric 2D crossing predicate \\
14 & \code{segment_current} & Thm.~\ref{thm:hydro}(4) & Oriented 2D finite-segment heat flux convergence and box-uniform vanishing of segment stretch flux \\
15 & \code{green_kubo} & Thm.~\ref{thm:ordinary-freq}(1) & Unique volume limits for ordered pairs \((x, h)\) and ordinary improper integral \(\int_0^M C_{x,h} \to \frac{1}{2}x\cdot h\) \\
16 & \code{real_frequency} & Thm.~\ref{thm:ordinary-freq}(2)--(3) & Ordered real-frequency limits (\(L\to\infty\), \(s\downarrow 0\), \(\omega\downarrow 0\)) with uniform convergence of ordinary partial integrals on \([0, 1/2]\) \\
17 & \code{iterated_heat_kernel} & Thm.~\ref{thm:kernel}(1) & Separate existence of inner volume limit \(S_\infty(T, R, t; k)\) for all \(t \ge 0\) and diffusive limit \(2\exp(-\norm{k}^2\tau/4)\) \\
18 & \code{fixed_subspace} & Thm.~\ref{thm:fluctuations}(3) & Characterization of invariant local fluctuations as \(c(H - 2VT)\) modulo static environmental closure \\
19 & \code{local_absolute_continuity} & Thm.~\ref{thm:flow}(1) & Almost-sure global completeness from two-port momentum and single-link internal marginal absolute continuities \\
20 & \code{full_group} & Thm.~\ref{thm:flow}(3) & Full two-sided group composition and regularity on one full-measure set under arbitrary box density reweighting \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize\renewcommand{\arraystretch}{1.04}
\caption{Concordance of comparison targets 21--40 in \code{Challenge.lean} and \code{Solution.lean} (namespace \code{PureHeat.Main}, \code{comparator.json} order) with the results of this paper.}
\label{tab:concordance-b}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.35cm}>{\raggedright\arraybackslash}p{2.55cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{PureHeat.Main.*}) & Paper result & Statement summary \\
\midrule
21 & \code{no_invariant_current} & Thm.~\ref{thm:orthogonality}(2) & Asymptotic orthogonality of heat and finite-strength stretch currents to all invariant local fluctuations \\
22 & \code{open_minimum} & Thm.~\ref{thm:open-min}(1)--(2), Thm.~\ref{thm:laplace}(4) & Equilibrium correlation match, stretch decoupling, least element of \(\overline{\mathcal{C}}\), commutativity of \(\inf\) and \(L\to\infty\), and DC limit \\
23 & \code{stretch_spectrum} & Thm.~\ref{thm:open-min}(3)--(4) & Equivalence of lag convergence with \(V^{-1}\sum c_i^2 \to B\), exact cost set \([\kappa^{\mathrm{open}}(s), \infty)\), \(\widehat{v}(s) > 0\), \(\widehat{v}(s) \to 0\) \\
24 & \code{iterated_tests} & Thm.~\ref{thm:iterated}(2) & Separate inner volume limits and \(R \to \infty\) vanishing for energy density and distributed currents (compact perturbation) \\
25 & \code{iterated_bond} & Thm.~\ref{thm:iterated}(2) & Separate inner volume limit and \(R \to \infty\) vanishing for a single 1D bond (compact perturbation) \\
26 & \code{iterated_segment} & Thm.~\ref{thm:iterated}(2) & Separate inner volume limit and \(R \to \infty\) vanishing for an oriented 2D segment (compact perturbation) \\
27 & \code{canonical_manifold} & Thm.~\ref{thm:manifold}(1)--(2) & Hausdorff second-countable smooth Darboux atlas, canonical and heat-current brackets, and global Hamilton trajectories \\
28 & \code{liouville_gibbs} & Thm.~\ref{thm:manifold}(4) & Finite positive Liouville--Gibbs partition function, measure-preserving extraction, flow invariance, and a.s.\ completeness \\
29 & \code{infinite_gibbs} & Thm.~\ref{thm:heights}(1) & Thermodynamic height limit \(\rho\), a.s.\ strict bound \(\abs{d_b} < 1/64\), and full-measure completeness across all common phases \\
30 & \code{smooth_cutoff} & Thm.~\ref{thm:iterated}(1) & Existence of smooth width-\(1\) cutoff regularization \(A_R = b + f_R(T_0 - b)\) matching \(T_0\) on \(\norm{x} \le R^2\) for \(R \ge 1\) (no Lipschitz hypothesis) \\
31 & \code{cutoff_tests} & Thm.~\ref{thm:iterated}(3) & Ordered limits (\(L\to\infty\) then \(R\to\infty\)) under \(A_R\) recovering uncut energy density and distributed current \\
32 & \code{cutoff_bond} & Thm.~\ref{thm:iterated}(3) & Ordered limits under \(A_R\) for a single 1D bond recovering the uncut limiting flux \\
33 & \code{cutoff_segment} & Thm.~\ref{thm:iterated}(3) & Ordered limits under \(A_R\) for an oriented 2D segment recovering the uncut surface flux \\
34 & \code{uniform_stretch} & Thm.~\ref{thm:hydro}(5) & Uniform vanishing of stretch flux across all bounded continuous profiles, boxes, and signed probes \(\sum \abs{c_\alpha} \le C/R\) \\
35 & \code{unique_trajectory} & Thm.~\ref{thm:manifold}(2) & Existence and uniqueness of global \code{HamiltonPath} solutions agreeing at any single real time \\
36 & \code{chart_volume} & Thm.~\ref{thm:manifold}(3) & Identification of pushed reference Liouville measure on every incoming chart domain with Lebesgue volume \\
37 & \code{all_invariant_fields} & Thm.~\ref{thm:orthogonality}(2) & Extension of asymptotic current orthogonality to arbitrary eventually \(L^2\)-bounded nonlocal time-invariant families \\
38 & \code{local_equilibrium} & Thm.~\ref{thm:heights}(2), Thm.~\ref{thm:fluctuations}(2) & Uniform finite-window total-variation convergence and closure membership of bounded and moment-convergent \(L^2\) Borel readings \\
39 & \code{infinite_preparation} & Thm.~\ref{thm:heights}(3), Thm.~\ref{thm:first-integrals}(2) & Stationary infinite-volume flow, classification of infinite-lattice first integrals, and TV convergence of local Gibbs tilts \\
40 & \code{finite_integrals} & Thm.~\ref{thm:first-integrals}(1) & Classification of all measurable first integrals on periodic boxes as \(G(D_L, H)\) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Module map}\label{subsec:app-modules}

To keep Sections~\ref{sec:intro}--\ref{sec:discussion} free of code identifiers, Tables~\ref{tab:module-map-a} and~\ref{tab:module-map-b} map the principal definitions and proof stages in the main text to the underlying Lean modules and declarations in \code{fourier-open-circuit-lean}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section Lean module map (Part~I: Sections~\ref{sec:model} and~\ref{sec:invariants}, covering the canonical model, Darboux manifold, height limits, and invariant observables).}
\label{tab:module-map-a}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.8cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules and declarations \\
\midrule
\S\ref{subsec:model-phase} & Torus, frame, barrier, symplectic form, angular law & \code{Challenge.lean} and \code{Heat/Specification.lean}: \code{Lattice.Torus}, \code{Lattice.Size}, \code{Lattice.volumes}, \code{Lattice.short}, \code{Lattice.wall}, \code{Lattice.angles}, \code{Mechanics.Frame}, \code{Mechanics.form}, \code{Mechanics.H}, \code{Mechanics.wind}, \code{Mechanics.clearBox}, \code{Mechanics.inside}, \code{Mechanics.liouville}, \code{Mechanics.ensemble} \\
\S\ref{subsec:model-scatter} & Dyadic row weights, open tiles, reversible scattering, exact moments & \code{Row.*} and \code{Gate.*} in \code{Heat/Specification.lean}; \code{Heat/Weights.lean}, \code{Heat/Positive.lean}, \code{Heat/Parity.lean}, \code{Heat/Grid.lean}, \code{Heat/Moments.lean}, \code{Heat/Address.lean}, \code{Heat/Tile.lean}, \code{Heat/Baker.lean}, \code{Heat/Canonical.lean}, \code{Heat/Volume.lean}, \code{Heat/Gibbs.lean}, \code{Heat/Walls.lean}, \code{Heat/Unfold.lean}, \code{Heat/GateMoments.lean} \\
\S\ref{subsec:model-flow} & Clock flow, pulses, Darboux atlas, brackets, uniqueness, Liouville--Gibbs & \code{Clock.*}, \code{Band.*}, \code{Mechanics.*} in \code{Heat/Specification.lean}; \code{Heat/Parallel.lean}, \code{Heat/Schedule.lean}, \code{Heat/Lattice.lean}, \code{Heat/LocalTime.lean}, \code{Heat/Safe.lean}, \code{Heat/Ensemble.lean}, \code{Heat/MarginalFlow.lean}, \code{Heat/LocalEnergy.lean}, \code{Heat/Mixture.lean}, \code{Heat/Oscillator.lean}, \code{Heat/Darboux.lean}--\code{Heat/FullAtlas.lean}, \code{Heat/Poisson.lean}--\code{Heat/Physical.lean}, \code{Heat/HamiltonPath.lean}--\code{Heat/PathUniqueness.lean}, \code{Heat/Liouville.lean}--\code{Heat/WrappedVolume.lean}, \code{Heat/InitialGibbs.lean} \\
\S\ref{subsec:inv-heights} & Log-concave height limit, no boundary mass, TV convergence, infinite tilts & \code{Heat/Rectangles.lean}, \code{Heat/Wall.lean}, \code{Heat/Quantile.lean}--\code{Heat/Midpoint.lean}, \code{Heat/Pressure.lean}, \code{Heat/RimChain.lean}--\code{Heat/WeakAngles.lean}, \code{Heat/Stripe.lean}--\code{Heat/InfiniteFlow.lean}, \code{Heat/EdgeDefect.lean}--\code{Heat/CylinderVariation.lean}, \code{Heat/LocalMoments.lean}, \code{Heat/BorelFields.lean}, \code{Heat/BulkModel.lean}, \code{Heat/JointPaths.lean}, \code{Heat/PatchBudget.lean}--\code{Heat/TiltedVariation.lean} \\
\S\ref{subsec:inv-first}--\ref{subsec:inv-fluct} & Internal-coordinate contraction, first integrals, specific heat, invariant fluctuations & \code{Charges.*} in \code{Heat/Specification.lean}; \code{Heat/Specific.lean}, \code{Heat/ContractV.lean}, \code{Heat/Contraction.lean}, \code{Heat/AllReturns.lean}, \code{Heat/StayBranch.lean}--\code{Heat/FirstIntegrals.lean}, \code{Heat/BranchScore.lean}--\code{Heat/LocalFields.lean}, \code{Heat/StaticOrthogonal.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section Lean module map (Part~II: Sections~\ref{sec:transport} and~\ref{sec:diffusion}, covering open-circuit conductivity, real-frequency transport, equilibrium heat kernel, and local Gibbs diffusion).}
\label{tab:module-map-b}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.8cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules and declarations \\
\midrule
\S\ref{subsec:trans-open} & Orthogonality, decoupling, open minimum, stretch spectrum & \code{Process.*}, \code{Charges.bulkOpen}, \code{Charges.costs} in \code{Heat/Specification.lean}; \code{Heat/Projection.lean}, \code{Heat/Rotation.lean}, \code{Heat/Open.lean}, \code{Heat/OpenFields.lean}, \code{Heat/PowerTrial.lean}--\code{Heat/VelocityWeight.lean}, \code{Heat/JointEntry.lean}, \code{Heat/Adjusted.lean}, \code{Heat/OpenMinimum.lean}, \code{Heat/Places.lean}--\code{Heat/WholeStretch.lean} \\
\S\ref{subsec:trans-laplace}--\ref{subsec:trans-real} & Martingale corrector, Laplace rate, ordinary GK, real frequency & \code{Reply.*}, \code{Frequency.*} in \code{Heat/Specification.lean}; \code{Heat/Fresh.lean}, \code{Heat/History.lean}, \code{Heat/Innovations.lean}, \code{Heat/Layer.lean}--\code{Heat/Conductivity.lean}, \code{Heat/Forecast.lean}--\code{Heat/BulkDC.lean}, \code{Heat/LagPrimitive.lean}--\code{Heat/Ordinary.lean}, \code{Heat/WaveSystem.lean}--\code{Heat/RealAxis.lean} \\
\S\ref{subsec:diff-kernel} & Binary tree scaling, adjoint reversal, equilibrium heat kernel & \code{Response.*} in \code{Heat/Specification.lean}; \code{Heat/Tree.lean}--\code{Heat/Uniform.lean}, \code{Heat/Mate.lean}--\code{Heat/Adjoint.lean}, \code{Heat/StructureFactor.lean}, \code{Heat/Marks.lean}--\code{Heat/FixedHeat.lean} \\
\S\ref{subsec:diff-hydro}--\ref{subsec:diff-iterated} & Heat equation, local Gibbs diffusion, 1D/2D currents, inner limits, cutoffs & \code{Cut.*}, \code{Spatial.Iterated} in \code{Heat/Specification.lean}; \code{Spatial.Regularization}, \code{Spatial.Ordered} in \code{Heat/ScaleSpecification.lean}; \code{Heat/KernelJet.lean}--\code{Heat/GlobalHeat.lean}, \code{Heat/Tilt.lean}--\code{Heat/Observables.lean}, \code{Heat/Differences.lean}--\code{Heat/Fick.lean}, \code{Heat/Empirical.lean}, \code{Heat/Simultaneous.lean}, \code{Heat/Distributed.lean}, \code{Heat/Line.lean}--\code{Heat/FourierOne.lean}, \code{Heat/Segment.lean}--\code{Heat/FourierTwo.lean}, \code{Heat/Envelope.lean}--\code{Heat/FreeCut.lean}, \code{Heat/LocalWeight.lean}--\code{Heat/Realizations.lean}, \code{Heat/FixedScale.lean}, \code{Heat/Cutoff.lean}, \code{Heat/CutoffLimits.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\subsection{Verification record}\label{subsec:app-record}

Full mechanical verification was executed on an x86-64 Linux host (Lean~4.36.0, Mathlib~v4.36.0, Python~3.12, \code{bubblewrap}~0.12.0) on December~26, 2026 via a single parallel pass (\code{VERIFY_JOBS=4 python3 -B scripts/profile.py}):
\begin{itemize}
  \item \emph{Clean build and exhaustive declaration audit (\code{scripts/verify.sh}).} Exit status~\code{0} in 1,063.74~s total elapsed wall time (including the dual-kernel comparator below; peak sampled process-tree PSS 9.30~GiB across 859 samples, peak sampled RSS 15.01~GiB). All 617 buildable modules (\code{Challenge}, 615 solution modules, and \code{scripts/Inventory}; longest import chain 223 modules) compiled cleanly into an empty output directory with zero warnings outside the 40 intentional \code{sorry} slots in \code{Challenge.lean}. The diagnostic \code{scripts/Interface.lean} audited the logical dependencies and permitted axioms (\code{HeatAudit.auditAll} via \code{Lake.Check.Axioms.loop}) of all 6,909 local logical kernel declarations in \code{Solution} (5,184 theorems and 1,527 definitions), all 544 non-placeholder declarations in \code{Challenge}, and all 44 declarations in the diagnostic environment \code{Interface}, while confirming that six compiler-generated auxiliaries (the unsafe recursors of \code{PureHeat.Tree} and \code{PureHeat.Reply} and the constructor-index implementation of \code{PureHeat.Tree}) lie outside the logical dependency closure. Separately, it verified exact theorem-type equality, permitted axioms (\code{Lake.Check.checkAxioms}), and transitive-definition agreement (\code{Lake.Check.compareAt}) between \code{Challenge} and \code{Solution} across all forty public comparison targets and their relevant dependencies.
  \item \emph{Dual-kernel Lake Comparator replay (\code{scripts/compare.sh}).} Inside \code{bubblewrap}, both the independent external checker \code{con-ron} (\code{v4.37.0-rc2}, \code{--jobs=2 --verified}, SHA-256 prefix \code{ef7244959fe5}) and Lean's default kernel independently accepted the 630,813,728-byte \code{Solution} export containing 71,074 declaration records (\code{con-ron} observed over approximately 21.23~s, peak RSS 0.47~GiB; \code{leanchecker} over approximately 139.25~s, peak RSS 0.99~GiB; exit status~\code{0}, \code{Your solution is okay!}).
  \item \emph{Standalone packaging and static checks.} All 616 mathematical Lean files (\code{Challenge.lean}, \code{Solution.lean}, and the 614 modules in \code{Heat/}), together with \code{scripts/Interface.lean}, \code{comparator.json}, the verbatim Apache-2.0 \code{LICENSE} (SHA-256 prefix \code{cfc7749b96f6}), \code{lakefile.toml}, \code{lake-manifest.json}, and \code{lean-toolchain}, remain byte-for-byte identical to the verified build (math Lean SHA-256 prefix \code{9b717e7c8541}). A single comment line in \code{scripts/Inventory.lean} was updated for standalone provenance with zero non-comment token changes across all 618 Lean files (comment-stripped code SHA-256 prefix \code{6cd3dc23e9bc}; final Lean SHA-256 prefix \code{4377226e5cf0}; final manifest SHA-256 prefix \code{71e2a37622af} across 634 inputs). Both \code{scripts/check.py --manifest} and the \code{PalomarSubmission} static suite (\code{e6254aed}) passed on the standalone tree.
\end{itemize}
These records document a local self-assessment rather than independent peer review or a hosted registry verdict, and the prose exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} carries no separate machine certification independent of the Lean proof terms.

\clearpage
\begingroup\raggedright

\endgroup

\end{document}